\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Metal Fins Minimize a Melting Slab's Latent-Heat Resistance Only If They Conduct Over Twice as Well as the Melting Material},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\newtheorem{openquestion}{Open Question}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\divg}{\nabla\cdot}
\newcommand{\Ste}{\mathrm{Ste}}
\newcommand{\Ra}{\mathrm{Ra}}
\newcommand{\Da}{\mathrm{Da}}
\newcommand{\Fo}{\mathrm{Fo}}
\newcommand{\Nu}{\mathrm{Nu}}
\newcommand{\Nub}{\overline{\mathrm{Nu}}_{\mathrm{melt}}}
\newcommand{\tmelt}{t_{\mathrm{melt}}}
\newcommand{\tbar}{\bar{t}_{\mathrm{melt}}}
\newcommand{\Om}{\Omega}
\newcommand{\Omp}{\Omega_p}
\newcommand{\Omf}{\Omega_f}
\newcommand{\Oms}{\Omega_s}
\newcommand{\Oml}{\Omega_\ell}
\newcommand{\GD}{\Gamma_D}
\newcommand{\GN}{\Gamma_N}
\newcommand{\one}{\mathbf{1}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\bJ}{\mathbf{J}}
\newcommand{\bxi}{\boldsymbol{\xi}}
\newcommand{\bnu}{\boldsymbol{\nu}}
\newcommand{\bmvec}{\mathbf{m}}
\newcommand{\bV}{\mathbf{V}}
\newcommand{\Dres}{\mathcal{D}_1}
\newcommand{\Fsurf}{\mathcal{F}_{\mathrm{surf}}}
\newcommand{\keff}{k_{\mathrm{eff}}}
\newcommand{\Steeff}{\mathrm{Ste}_{\mathrm{eff}}}
\newcommand{\Raeff}{\mathrm{Ra}_{\mathrm{eff}}}
\newcommand{\RaD}{\mathrm{Ra}_D}

\title[Limits of melting and freezing]{Metal Fins Minimize a Melting Slab's Latent-Heat Resistance Only If They Conduct Over Twice as Well as the Melting Material}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25771424}{December 30, 2026, 01:08 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WKRNZ.VWGKJ}{mathpreprints.org/WKRNZ.VWGKJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Materials that melt can store much heat, but paraffin and similar materials conduct it badly, so engineers add metal fins and foams. What is the best that the metal can do? Take a slab that is heated from one face and contains a given volume fraction $\phi$ of a metal that conducts $r$ times as well as the melting material. The latent-heat resistance of an arrangement bounds its time of complete melting from below and, with a correction for sensible heat, its mean melting time from above. We find, in closed form, the smallest value of this resistance over all three-dimensional arrangements of the metal. For $1<r\le2$ fins are never optimal: the best place for the metal is behind the melting material, where it carries no heat. For $r>2$ thin fins with ever finer spacing approach the smallest value, and no arrangement attains it. If $\phi$ is below $\phi_c=\frac{r-2}{2(r-1)}$, the fins become thinner by an explicit inverse-square formula; for $\phi\ge\phi_c$ they have constant thickness, and for $\phi>\phi_c$ a cap of pure metal closes them.

The proof tests the heat balance with functions that are fixed to the heated wall, so the moving boundary between solid and liquid never has to be known. The same method gives three more laws for bounded three-dimensional containers. When a slab melts from below, natural convection in the melt cannot raise the mean melting rate above an explicit ceiling of order $\mathrm{Ra}^{1/2}$ in the Rayleigh number, whatever shape the melting front takes. When it melts from above and starts at rest with little heat, the ceiling does not depend on $\mathrm{Ra}$. For melting in metal foams, one ceiling covers conduction, Darcy flow and Brinkman flow. When heat is stored and released periodically by conduction, the dissipation has an explicit floor, and in the reduced one-dimensional problem with a sharp melting front the best possible charging dissipates exactly $4/3$ times its share of the floor. A fifth law follows from the balance of free energy: an isotropic crystal that grows in the interior of a melt, with everything at the temperature of the cold wall at the start, gains at most the area $2/R^*$ per unit of new solid volume, where $R^*$ is the critical nucleation radius. The laws for convection hold for weak solutions with the usual energy inequalities, and the law for crystals holds for smooth evolutions up to the first change of topology. We compare all five laws with simulations, and four of them with published data.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/WKRNZ.VWGKJ}{mathpreprints.org/WKRNZ.VWGKJ} and \href{https://github.com/david44hello/paper_melting_freezing_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 01:08 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25771424}{doi:10.5281/zenodo.25771424} (latest \href{https://doi.org/10.5281/zenodo.25771423}{25771423}) \textperiodcentered{} \href{https://github.com/david44hello/paper_melting_freezing_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_melting_freezing_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Thermal batteries store heat by melting a solid and give it back when the liquid freezes. Heat sinks for electronics work in the same way, and because paraffin conducts heat badly, they contain aluminum or copper fins and foams. The same physics shapes alloys when they solidify and ice shelves when they melt from below. In all these systems the boundary between solid and liquid moves, and nobody knows in advance where it will be. This has been the difficulty of the subject since Stefan's work on the growth of polar ice~\cite{Stefan1891}.

This paper proves five laws that need no knowledge of where the moving boundary lies. The second one answers a practical question: where should the metal go? For a slab that is heated from one face, we compare all three-dimensional arrangements of a given amount of metal and find the smallest possible latent-heat resistance in closed form. The answer changes when the metal conducts exactly twice as well as the melting material. Up to this ratio, fins are never the best choice, and the metal belongs behind the melting material. Above it, ever finer fins approach the optimum, which no arrangement attains, and we give their shape explicitly. Table~\ref{tab:known} shows what was known and what we add.

\begin{table}[t]
\centering
\caption{What was known, and what this paper proves.}
\label{tab:known}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
 & \textbf{Known before} & \textbf{Proved here} \\
\midrule
Theorem~\ref{thm:rb_stefan}:\newline melting with convection & Heat transport of order $\Ra^{1/2}$ at most between fixed walls~\cite{Doering1996}; simulations and stability analysis with a melting boundary~\cite{Vasil2011,Favier2019,Esfahani2018,Ravichandran2021} & An explicit ceiling of order $\Ra^{1/2}$ for the mean melting rate from below, for every shape of the melting front; a ceiling without $\Ra$ for melting from above, if the melt starts at rest with little heat \\
\addlinespace
Theorem~\ref{thm:composite}:\newline metal fins & Comparison theorems for freezing of a homogeneous body~\cite{Gustafsson1989}; bounds for effective conductivity~\cite{Hashin1962,Milton2002}; optimal design with two conductors~\cite{Allaire2002,Vrdoljak2016}; trees are not optimal for conduction~\cite{Yan2018} & For a slab heated from one face: the smallest latent-heat resistance over all arrangements of the metal, in closed form; the critical ratio $r_c=2$; three regimes, each with its optimal profile; for $r>2$ no arrangement attains the optimum, and thin fins approach it. For every container: bounds for two melting times \\
\addlinespace
Theorem~\ref{thm:darcy}:\newline metal foams & Heat transport at most linear in the Darcy--Rayleigh number between fixed walls~\cite{Otero2004} & One ceiling for the melting rate in a foam, which covers conduction, Darcy flow and Brinkman flow \\
\addlinespace
Theorem~\ref{thm:cyclic}:\newline charge and discharge & The best single melting stroke in one dimension~\cite{Gordon1990,Xia2010} & A floor for the dissipation of every periodic conductive cycle in three dimensions; it is not attained at a finite period if the stored heat fixes the temperature and changes at all; the best stroke of~\cite{Xia2010} dissipates exactly $4/3$ times its share of the floor \\
\addlinespace
Theorem~\ref{thm:dendrite}:\newline crystal growth & Energy balances with surface tension~\cite{Gurtin1986,Luckhaus1990}, also for driven anisotropic growth~\cite{Barrett2014} & Extension to conductivity tensors that vary in space and to contact with a wall; explicit diffusive and kinetic corrections; at most the area $2/R^*$ per unit of new solid volume for an interior isotropic crystal, if everything starts at the temperature of the wall \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The five laws in plain words}\label{sec:plain}
Let the slab have the height $H$ and the cross-section $A_\perp$. Its heated face is held at the temperature $\Delta T$ above the melting point, and all other faces are insulated. The melting material has the density $\rho$, the conductivity $k$, the specific heat $c_p$ and the latent heat $L$ per unit mass. The Stefan number $\Ste=c_p\Delta T/L$ compares sensible with latent heat, and the Rayleigh number $\Ra$ measures the strength of buoyancy. The mean melting rate is measured by the Nusselt number
\[
  \Nub=\frac{\rho L H^2}{2k\Delta T\,\tmelt},
\]
where $\tmelt$ is the time of complete melting. Pure conduction from an initially solid slab gives $\Nub\to1$ as $\Ste\to0$. The precise hypotheses stand in Sections~\ref{sec:thm1}--\ref{sec:thm5}.
\begin{enumerate}
\item \emph{Melting with convection (Theorem~\ref{thm:rb_stefan}).} If the slab is heated from below, then
\[
  \Nub \le \frac{1}{(1-\eta_0)^2}\left[1 + \frac{2\sqrt{2}}{\pi^2}\sqrt{\big((1+\Ste)\Ra + \mathcal{K}_0\big)\!\left(1+\tfrac{1}{2}\Ste\right)}\right],
\]
whatever shape the melting front takes. Here $\eta_0<1$ is the heat that the slab contains at the start, as a fraction of the total latent heat, and $\mathcal{K}_0$ is the dimensionless kinetic energy at the start. Now let the slab be heated from above and start at rest, and let $\mu_0^{(\mathrm{top})}$ be a weighted average of the initial heat, again as a fraction of the latent heat. If $\mu_0^{(\mathrm{top})}<1$, the ceiling is $1/(1-\mu_0^{(\mathrm{top})})$. It contains neither $\Ra$ nor $\Ste$. For heating from below, the theorem also bounds the total viscous dissipation and the time during which the upper face stays at the melting point.

\item \emph{Metal fins (Theorem~\ref{thm:composite}).} Now a part of the slab with the volume fraction $\phi$ is metal, which conducts $r=k_f/k_p>1$ times as well as the melting material and does not melt. Heat moves by conduction only, and the slab is solid and at the melting point when heating starts. The \emph{latent-heat resistance} $\Dres$ is the Dirichlet energy of the steady temperature field that a uniform heat source $\rho L$ in the melting material would produce. In any container, not only in a slab, it bounds the time $\tmelt$ of complete melting from below and the mean melting time $\tbar$ from above:
\[
  \frac{\Dres}{\Delta T\,E_L}\le\tmelt,\qquad
  \tbar\le\frac{\Dres+\Delta T\int_\Om C\,u_1\,\dd x}{\Delta T\,E_L},
\]
where $E_L$ is the total latent heat, $C$ the heat capacity and $u_1$ the steady field just described. For the slab we find the infimum of $\Dres$ over all measurable arrangements of the metal. In units of $(\rho L)^2|A_\perp|H^3/k_p$ it is a function $J^*(r,\phi)$ with three regimes, separated by $r=2$ and by the curve $\phi_c(r)=\frac{r-2}{2(r-1)}$:
\begin{itemize}
\item For $1<r\le2$, $J^*=(1-\phi)^3/3$. The optimum puts the melting material directly at the heated face and all metal behind it.
\item For $r>2$ and $\phi<\phi_c(r)$, the metal belongs into fins that start at the heated face and become thinner toward the other face. Their thickness is a constant minus an explicit inverse-square term. They end before they reach the insulated face.
\item For $r>2$ and $\phi\ge\phi_c(r)$, $J^*=\frac{4(r-1)}{3r^2}(1-\phi)^3$. The fins fill the constant fraction $\phi_c(r)$ of each cross-section below a cap of pure metal at the insulated face. The cap vanishes at $\phi=\phi_c(r)$.
\end{itemize}
For $r>2$ no arrangement attains the infimum. Vertical fins with the spacing $\ell_\perp$ come within $O(\ell_\perp^2/H^2)$ of it if the cross-section is a rectangle. If first $r\to\infty$ and then $\phi\to0$, the resistance of uniform fins tends to $4/3$ of the infimum.

\item \emph{Metal foams (Theorem~\ref{thm:darcy}).} Let the melting material fill a rigid homogeneous foam that has locally the same temperature. One explicit ceiling for $\Nub$ then holds from pure conduction up to strong convection. Let $\Raeff$ be the Rayleigh number formed with the conductivity of the foam, $\Da$ the Darcy number (permeability divided by $H^2$), and $\RaD=\Da\,\Raeff$. Without viscous stress in the liquid (Darcy flow), the ceiling grows at most linearly with $\RaD$. With it (Brinkman flow), the ceiling grows at most like $\Raeff^{1/2}$. For heating from above there is again a ceiling without $\Raeff$, under the same conditions as in (1).

\item \emph{Charge and discharge (Theorem~\ref{thm:cyclic}).} A thermal battery of any shape stores and releases heat by conduction with the period $\tau_c$. Between two instants of the cycle, a time $\tau_+$ apart, the stored heat changes by $\Delta h_+(x)$, and it changes back during the remaining time $\tau_-=\tau_c-\tau_+$. The dissipation of the cycle obeys
\[
  \int_0^{\tau_c}\!\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd t\;\ge\;\Big(\frac1{\tau_+}+\frac1{\tau_-}\Big)\|\Delta h_+\|_{H^{-1}_K(\Om)}^2 .
\]
This gives floors for the production of entropy and a ceiling for the round-trip exergy efficiency. If the stored heat fixes the temperature at each point, and $\Delta h_+\neq0$, the floor is not attained at a finite period. In one dimension, in the quasi-steady limit $\Ste\to0$ with a sharp front that crosses the whole slab, the best front moves like $t^{2/3}$, as Xia, Chen, and Sun found~\cite{Xia2010}. We prove that its dissipation is exactly $4/3$ of $\|\Delta h_+\|_{H^{-1}_k}^2/\tau_+$, the share of the floor that belongs to charging, and that this optimum is unique in a large class of fronts.

\item \emph{Crystal growth (Theorem~\ref{thm:dendrite}).} A crystal grows into a melt with surface tension and, possibly, attachment kinetics. The balance of free energy bounds the surface energy that it can gain. For an isotropic crystal that does not touch the wall, in a melt that starts at the uniform temperature $T_m-\Delta T_{\mathrm{sub}}$ of the cold wall, the gain in area obeys
\[
  \frac{\Delta A}{\Delta V_s}\le\frac{2}{R^*},\qquad R^*=\frac{2\sigma T_m}{\rho L\,\Delta T_{\mathrm{sub}}},
\]
as long as the solid volume has grown, $\Delta V_s>0$. Here $T_m$ is the melting temperature, $\sigma$ the surface tension and $R^*$ the critical nucleation radius. Diffusion and attachment kinetics lower the ceiling by explicit amounts, and under explicit conditions the final surface energy is not larger than the initial one.
\end{enumerate}
Four limits of these results should be said at once. Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy} hold for weak solutions that satisfy the stated energy inequalities; we do not prove that such solutions exist. Theorem~\ref{thm:composite} minimizes the resistance $\Dres$, which bounds the melting times, and not the melting time itself. The factor $4/3$ in Theorem~\ref{thm:cyclic} belongs to a reduced one-dimensional problem. Theorem~\ref{thm:dendrite} takes a smooth evolution as given, up to the first change of topology, and says nothing about the linear stability of the crystal surface. Section~\ref{sec:discussion} lists all hypotheses.

\subsection{Idea of the proof}\label{sec:idea}
The first four laws rest on one device. The fifth starts from the balance of free energy and uses the device only for its diffusive correction. The heat balance is a conservation law for the enthalpy $h$, which jumps by the latent heat $\rho L$ at the moving boundary. In its weak form it can be tested with any fixed function $\psi$ that vanishes on the heated wall, and then the moving boundary does not appear. Each of the four laws has its own test function.

\emph{Convection (Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy}).} For heating from below we take $\psi=\min(z/\delta,1)$. At the time of complete melting, the left side of the balance is at least the total latent heat minus small corrections. The right side is the heat conducted through a layer of thickness $\delta$ at the wall, plus the heat that the flow carries inside this layer. The flow vanishes in the solid and has no net flux through any horizontal slice. So the latent heat drops out of the convective term, and $\theta=T-T_m$ may be replaced by $\theta-\Delta T$. Both $u_z$ and $\theta-\Delta T$ vanish at the wall, so Poincar\'e's inequality makes the convective term small when $\delta$ is small. The dissipation that enters is bounded as well: the test function $\psi=z$ shows that the total work of buoyancy is at most a fixed multiple of the heat that the slab can store. The sharp inequality $\|\partial_z u_z\|_2\le\frac12\|\nabla\bu\|_2$ for incompressible flow improves the constant, and the best $\delta$ gives the ceiling. For heating from above we take $\psi=H-z$. If the melt starts at rest, the work of buoyancy cannot be negative, and with this sign it can be dropped from the bound.

\emph{Fins (Theorem~\ref{thm:composite}).} Let $u_1$ solve $-\nabla\cdot(K\nabla u_1)=\rho L\,\one_{\Omp}$, with $u_1=0$ on the heated wall. The test function $\psi=u_1$ turns the heat balance into the identity
\[
  \int_\Om u_1h(\cdot,t)\,\dd x+\int_0^t\!\!\int_{\Omp}\rho L\,\theta\,\dd x\,\dd\tau=\Delta T\,E_L\,t,
\]
and both bounds for the melting times follow. To find the smallest $\Dres$ on a slab, we first bound it from below by using only functions of the height $z$ in Dirichlet's principle. The bound depends on the arrangement only through the metal fraction $\tilde a(\zeta)$ of the slice at the height $\zeta=z/H$. With $\hat a=(1+(r-1)\tilde a)/r$ and $y(\zeta)=\int_\zeta^1(1-\hat a)\,\dd s$, it is a multiple of $\int_0^1y^2/\hat a\,\dd\zeta$. For every function $q$,
\[
  \frac{y^2}{\hat a}=2qy-q^2\hat a+\frac{(y-q\hat a)^2}{\hat a}.
\]
After one integration by parts, the first two terms are linear in $\hat a$. In each of the three regimes a suitable $q$ makes this linear part smallest at the optimal profile, for the given amount of metal, and the square vanishes there and nowhere else. This gives the minimum and its uniqueness. In the other direction, we cut the slab into thin vertical fins with the optimal profile and write down an explicit heat flux. By Thomson's principle its energy bounds $\Dres$ from above, and it exceeds the minimum only by $O(\ell_\perp^2/H^2)$. For $r>2$ the minimum itself is out of reach: in an optimal arrangement the field $u_1$ would depend on $z$ alone, although metal without a heat source and melting material with one lie side by side.

\emph{Cycles (Theorem~\ref{thm:cyclic}).} Let $\psi_*$ be the steady potential with the source $\Delta h_+$. We test with $\psi_*$ and use the Cauchy--Schwarz inequality, separately for charge and discharge. Equality would force the temperature profiles $T_w(t)-\psi_*/\tau_+$ during charge and $T_w(t)+\psi_*/\tau_-$ during discharge. The same stored heat would then occur at two different temperature profiles, which is impossible if the stored heat fixes the temperature. For a sharp front at the position $s(t)$ in one dimension, the dissipation is proportional to $\int s\dot s^2\,\dd t=\int\dot g^2\,\dd t$ with $g=\frac23s^{3/2}$. It is smallest when $g$ grows linearly in time, so $s\propto t^{2/3}$.

\emph{Crystals (Theorem~\ref{thm:dendrite}).} Here the interface is smooth, and we follow it. The surface energy plus the sensible heat term minus the driving term forms a free energy that decreases at the rate of the total dissipation. We integrate this balance in time, which gives the bound $2/R^*$. The Cauchy--Schwarz inequality for a fixed potential bounds the dissipation from below and sharpens the result.

\subsection{Earlier work and what is new}\label{sec:earlier}
\emph{Convection.} Doering and Constantin~\cite{Doering1996} introduced the background-field method for convection between fixed walls and proved $\Nu\le c\,\Ra^{1/2}$. Otero et al.~\cite{Otero2004} proved $\Nu\le c\,\RaD$ for a porous layer. When the solid melts, the shape of its surface and the convection cells influence each other~\cite{Vasil2011,Favier2019,Esfahani2018,Ravichandran2021}. In the simulations of Favier, Purseed, and Duchemin~\cite{Favier2019}, the scalloped front locks the convection cells, and at times the heat flux exceeds the known correlations for flat walls. Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy} give, to our knowledge, the first ceilings of this kind for a melting solid with general initial perturbations. Convective melting has been measured in gallium, in paraffin and in metal foams~\cite{Hale1980,Okada1984,Gau1986,Campbell1994,Lafdi2007,Xiao2013,Mancin2015,Diani2021,Khan2025}. For foams we use the model of Darcy, Brinkman and Forchheimer in its standard form~\cite{Nield2013}.

\emph{Fins.} The transformation that turns the Stefan problem into a problem for the time integral of the temperature goes back to Baiocchi~\cite{Baiocchi1972} and Duvaut~\cite{Duvaut1973}. With it, Gustafsson and Mossino~\cite{Gustafsson1989} proved isoperimetric comparisons for solid volume and freezing time in a homogeneous isotropic body. Classical results for two conductors bound the effective conductivity of a mixture~\cite{Hashin1962,Milton2002} or treat optimal design by relaxation~\cite{Allaire2002,Vrdoljak2016}. Bejan~\cite{Bejan1997} proposed tree-shaped networks to cool a volume that generates heat, and Yan, Wang, and Sigmund~\cite{Yan2018} showed that trees are not optimal for heat conduction. In our problem the heat source is not uniform: it vanishes inside the metal, because only the other material melts. Recent studies of fins and foams in melting materials are numerical or empirical~\cite{Proia2026,Singh2026}. The closed form $J^*(r,\phi)$, the critical ratio $r_c=2$ and the three regimes are, to our knowledge, new.

\emph{Cycles.} Gordon, Rubinstein, and Zarmi~\cite{Gordon1990} minimized the entropy production of a single melting or freezing stroke in one dimension. Xia, Chen, and Sun~\cite{Xia2010} minimized the quadratic (entransy) dissipation in the same setting. They found the front $s\propto t^{2/3}$, the wall superheat $\propto t^{1/3}$ and the saving of $1/9$ compared with a constant wall temperature, and they contrasted their optimum with that of~\cite{Gordon1990}. The two agree to leading order when the wall superheat is small compared with the melting temperature. We recover the optimum of~\cite{Xia2010} and claim no priority for it. The floor for periodic cycles in three dimensions, the proof that it is not attained, and the factor $4/3$ are, to our knowledge, new. The link between entropy production and lost work is the theorem of Gouy and Stodola~\cite{Gouy1889}.

\emph{Crystals.} Theorem~\ref{thm:dendrite} extends known balances. Gurtin~\cite{Gurtin1986} and Luckhaus~\cite{Luckhaus1990} found the Lyapunov identities without a driving wall temperature. Barrett, Garcke, and N\"urnberg~\cite{Barrett2014} found the balance for driven anisotropic growth with unequal conductivities and attachment kinetics. We add conductivity tensors that vary in space, contact with a wall under the Herring--Young condition~\cite{Taylor1992}, evolutions that become smooth only after the start, and the explicit diffusive and kinetic corrections. The result complements the linear stability theory of Mullins and Sekerka~\cite{Mullins1964} and the classical studies of dendrites~\cite{Huang1981,Glicksman1994,Karma1998,Kammer2006,Sari2024PbSn}. Recent work on the diffusive Stefan problem treats the regularity and the stability of the free boundary~\cite{Engelstein2025,Paiano2026}; we do not use it.

\emph{Plan.} Section~\ref{sec:notation} fixes the notation. Sections~\ref{sec:thm1}--\ref{sec:thm5} state and prove the five theorems. Section~\ref{sec:numerics} compares them with simulations and published data. Section~\ref{sec:discussion} lists the hypotheses once more and names four open problems.

\section{Global Notation and Functional Framework}
\label{sec:notation}

Throughout, $\Om \subset \R^3$ denotes a bounded open Lipschitz domain. Whenever a prismatic slab container is specified, $\Om = A_\perp \times (0, H)$ where $A_\perp \subset \R^2$ is a bounded open Lipschitz cross-section of area $A := |A_\perp| > 0$, slab height $H > 0$, horizontal slice $S_z := A_\perp \times \{z\}$, and volume $|\Om| = A H$. We reserve uppercase $H$ exclusively for slab height (and Sobolev spaces $H^1, H^{-1}, H^{1/2}$), denoting volumetric enthalpy density by lowercase $h(x,t)$.

A few letters have two uses, which the context separates. $T$ is the temperature, and in time intervals such as $[0,T]$ the final time. $T_0$ is the ambient reference temperature in Section~\ref{sec:thm4} and the initial temperature in Section~\ref{sec:thm5}. $\phi$ is the volume fraction of the metal, and in the proof of Theorem~\ref{thm:rb_stefan} the function $\phi(z)=(1-z/\delta)_+$. $A$ is the area of the cross-section, and in Section~\ref{sec:thm5} $A(t)$ is the area of the interface. $K$ is a conductivity tensor, while $K_0$, $K_{0,\varepsilon}$, $\mathcal{K}_0$ and $\mathcal{K}_{0,\varepsilon}$ measure the initial kinetic energy and $K_{\mathrm{perm}}$ is a permeability.

For a relatively open driven boundary patch $\GD \subset \partial\Om$ with $\mathcal{H}^2(\GD \cap \partial\Om_j) > 0$ for every connected component $\Om_j$ of $\Om$ (shortened below to $\mathcal{H}^2(\GD) > 0$ on every connected component; insulated remainder $\GN := \partial\Om\setminus\GD$), let $\gamma_0 : H^1(\Om) \to H^{1/2}(\partial\Om)$ be the Sobolev trace operator~\cite{Adams2003} and define the closed subspace
\begin{equation}
  V := H^1_{\GD}(\Om) := \{v \in H^1(\Om) : \gamma_0(v) = 0 \text{ a.e.\ on } \GD\},
\end{equation}
with continuous dual $V'$ and duality pairing $\langle \cdot, \cdot \rangle_{V', V}$. By the mixed-boundary Friedrichs--Poincar\'e inequality on bounded Lipschitz domains~\cite{Adams2003,Evans2010}, $\|\nabla v\|_{L^2(\Om)}$ is an equivalent norm on $V$: indeed, if a sequence $v_n \in V$ satisfied $\|v_n\|_{L^2(\Om)} = 1$ and $\|\nabla v_n\|_{L^2(\Om)} \to 0$, Rellich--Kondrachov compactness on each connected component of $\Om$ would yield a subsequence converging strongly in $H^1(\Om)$ to a function $v$ that is constant on every connected component, and continuity of $\gamma_0 : H^1(\Om)\to L^2(\partial\Om)$ together with $\mathcal{H}^2(\GD)>0$ on every component forces $v \equiv 0$, contradicting $\|v\|_{L^2(\Om)} = 1$.

For any symmetric uniformly elliptic conductivity tensor $K \in L^\infty(\Om; \R^{3\times 3}_{\mathrm{sym}})$ satisfying $k_{\min}|\boldsymbol{\xi}|^2 \le \boldsymbol{\xi}\cdot K(x)\boldsymbol{\xi} \le k_{\max}|\boldsymbol{\xi}|^2$ a.e.\ ($0 < k_{\min} \le k_{\max} < \infty$), equip $V$ with inner product $\langle u, v\rangle_K := \int_\Om \nabla u\cdot K\nabla v\,\dd x$ and norm $\|u\|_{H^1_K} := \langle u, u\rangle_K^{1/2}$. The induced dual norm on $f \in V'$ is
\begin{equation}
  \|f\|_{H^{-1}_K(\Om)} := \sup_{\substack{\psi \in V \\ \|\psi\|_{H^1_K} > 0}} \frac{\langle f, \psi\rangle_{V', V}}{\|\psi\|_{H^1_K}} = \|\psi_f\|_{H^1_K},
\end{equation}
where $\psi_f \in V$ is the unique Lax--Milgram weak solution~\cite{Evans2010} of $\langle \psi_f, \psi\rangle_K = \langle f, \psi\rangle_{V', V}$ for all $\psi \in V$ (specializing to $\langle f, \psi\rangle_{V',V} = \int_\Om f\psi\,\dd x$ when $f \in L^2(\Om)$), with $\|0\|_{H^{-1}_K(\Om)} := 0$.

The maximal monotone Heaviside graph is $\mathcal{H}(\theta) := \{0\}$ for $\theta < 0$, $[0,1]$ for $\theta = 0$, and $\{1\}$ for $\theta > 0$. To make complete-melting hitting times independent of space-time null-set modifications, we use the standard weak-continuity time-trace lemma~\cite{Lions1972,Temam1984}:

\begin{lemma}[Canonical enthalpy time-trace representative]
\label{lem:trace}
Let $T > 0$ and suppose $h \in L^\infty(\Om\times(0,T)) \cap H^1(0,T; V')$. Then $h$ admits a unique representative in $C([0,T]; V') \cap C_w([0,T]; L^2(\Om))$. In particular, the spatial section $h(\cdot, t) \in L^2(\Om)$ is uniquely defined for every $t \in [0,T]$, any space-time a.e.\ bound $a(x) \le h(x,t) \le b(x)$ with $a, b \in L^2(\Om)$ holds a.e.\ in $\Om$ for every $t \in [0,T]$, and for any $g \in L^2(\Om)$ the set $\{t \in [0,T] : h(\cdot, t) \ge g \text{ a.e.\ in }\Om\}$ is closed in $[0,T]$.
\end{lemma}

\begin{proof}
Since $H^1(0,T; V') \hookrightarrow C([0,T]; V')$ and $L^2(\Om)$ embeds continuously and densely into $V'$, the Lions--Magenes weak-continuity lemma (\cite{Lions1972}, Ch.~3, Lemma~8.1; \cite{Temam1984}, Ch.~III, Lemma~1.4) yields a unique representative in $C_w([0,T]; L^2(\Om))$. For every nonnegative $\varphi \in L^2(\Om)$, the map $t \mapsto \int_\Om (h(x,t) - g(x))\varphi(x)\,\dd x$ is continuous on $[0,T]$, so the intersection of $\{t : \int_\Om (h(\cdot,t) - g)\varphi\,\dd x \ge 0\}$ over all $\varphi \ge 0$ in $L^2(\Om)$ is closed, and similarly for the upper and lower a.e.\ bounds.
\end{proof}

Throughout Theorems~\ref{thm:rb_stefan}--\ref{thm:cyclic}, $h(\cdot, t)$ (respectively $h_{\mathrm{eff}}(\cdot,t)$ in Theorem~\ref{thm:darcy}) always denotes this canonical representative.

\section{3D Rayleigh--B\'enard--Stefan Convective Melting}
\label{sec:thm1}

Let $\Om = A_\perp \times (0, H)$ ($A = |A_\perp| > 0$, $H > 0$). Consider a pure substance of equal solid and liquid density $\rho_s = \rho_\ell = \rho > 0$, liquid specific heat $c_p > 0$, latent heat $L > 0$, liquid thermal conductivity $k > 0$ ($\alpha := k/(\rho c_p)$), dynamic viscosity $\mu > 0$ ($\nu := \mu/\rho$), and thermal expansion coefficient $\beta > 0$ in gravity $-g\mathbf{e}_z$ ($g \ge 0$). Set $\theta := T - T_m$, wall superheat $\Delta T > 0$, total latent energy $E_L := \rho L A H$, Stefan number $\Ste := \frac{c_p\Delta T}{L} > 0$, and Rayleigh number $\Ra := \frac{g\beta\Delta T H^3}{\nu\alpha} \ge 0$.

Assume $(\theta, \chi, \bu)$ is a weak Leray--Hopf Boussinesq--Stefan solution on $[0, T]$ ($T > 0$) with admissible initial data $(\theta_0, \chi_0, \bu_0)$ (allowing arbitrary non-planar initial melt seeds and/or initial velocity perturbations so that planar conductive symmetry is genuinely broken):
\begin{itemize}
  \item[\textbf{(H1.0)}] $0 \le \theta_0 \le \Delta T$ a.e.\ in $\Om$, $\chi_0 \in [0,1]$ with $\chi_0 \in \mathcal{H}(\theta_0)$ a.e., $h_0 := \rho c_p\theta_0 + \rho L\chi_0 \in L^\infty(\Om)$ with initial enthalpy fraction $\eta_0 := \frac{1}{E_L}\int_\Om h_0(x)\,\dd x \in [0,1)$; and $\bu_0 \in L^2(\Om)^3$ with $\divg\bu_0 = 0$ in $\mathcal{D}'(\Om)$, $\bu_0\cdot\bn|_{\partial\Om} = 0$, $\bu_0 = \mathbf{0}$ a.e.\ on $\{\chi_0 < 1\}$, initial kinetic energy $K_0 := \frac{1}{2}\rho\|\bu_0\|_{L^2(\Om)}^2 \ge 0$, and dimensionless initial-energy parameter $\mathcal{K}_0 := \frac{2\rho c_p\Delta T H^2 K_0}{\mu\alpha E_L} \ge 0$ (strictly independent of $g\beta$).
  \item[\textbf{(H1.1)}] $\theta \in L^\infty(\Om\times(0,T)) \cap L^2(0,T; H^1(\Om))$ with $0 \le \theta \le \Delta T$ a.e.; $\chi \in L^\infty(\Om\times(0,T); [0,1])$ with $\chi \in \mathcal{H}(\theta)$ a.e.; $h := \rho c_p\theta + \rho L\chi \in L^\infty(\Om\times(0,T))$ with $h(\cdot,0) = h_0$.
  \item[\textbf{(H1.2)}] $\bu \in L^\infty(0,T; L^2(\Om)^3) \cap L^2(0,T; H_0^1(\Om)^3)$ with $\divg\bu = 0$ in $\mathcal{D}'(\Om)$ and $\bu = \mathbf{0}$ a.e.\ on $\{\chi < 1\}$ (sharp-interface no-flow condition, excluding mushy-zone seepage).
  \item[\textbf{(H1.3)}] Either bottom heating ($\GD = A_\perp \times \{0\}$) or top heating ($\GD = A_\perp \times \{H\}$), with $\gamma_0(\theta) = \Delta T$ a.e.\ on $\GD \times (0,T)$ and adiabatic condition on $\GN = \partial\Om\setminus\GD$.
  \item[\textbf{(H1.4)}] $h \in H^1(0,T; V')$ satisfies $\partial_t h + \divg(h\bu) = \divg(k\nabla\theta)$ in $L^2(0,T; V')$, i.e., for every $t \in [0,T]$ and every $\psi \in V$,
  \begin{equation}
    \int_\Om \big(h(x,t) - h_0(x)\big)\psi(x)\,\dd x - \int_0^t\int_\Om h\,\bu\cdot\nabla\psi\,\dd x\,\dd\tau = -\int_0^t\int_\Om k\nabla\theta\cdot\nabla\psi\,\dd x\,\dd\tau;
    \label{eq:rb_weak}
  \end{equation}
  for a.e.\ $t \in (0,T]$, the parabolic enthalpy-dissipation and Leray--Hopf kinetic-energy inequalities hold:
  \begin{align}
    \int_0^t\int_\Om k|\nabla\theta|^2\,\dd x\,\dd\tau &\le \int_\Om \big[\Psi_{\mathrm{th}}(\theta(t),\chi(t)) - \Psi_{\mathrm{th}}(\theta_0,\chi_0)\big]\,\dd x, \label{eq:rb_diss}\\
    \frac{1}{2}\rho\|\bu(t)\|_{L^2(\Om)}^2 + \mu\int_0^t\|\nabla\bu(\tau)\|_{L^2(\Om)}^2\,\dd\tau &\le K_0 + \rho g\beta\int_0^t\int_\Om u_z\theta\,\dd x\,\dd\tau, \label{eq:rb_ke}
  \end{align}
  where $\Psi_{\mathrm{th}}(\theta,\chi) := \Delta T\,\rho L\chi + \rho c_p\theta(\Delta T - \theta/2) \ge 0$ a.e.\ on $0 \le \theta \le \Delta T$.
\end{itemize}

Using Lemma~\ref{lem:trace}, define the closed complete-melting set $\mathcal{M} := \{t \in [0,T] : h(\cdot,t) \ge \rho L \text{ a.e.\ in }\Om\}$ (note $0 \notin \mathcal{M}$ since $\eta_0 < 1$, and $h \ge \rho L \iff \chi = 1$ a.e.). Set $\tmelt := \min\mathcal{M}$ if $\mathcal{M} \neq \varnothing$ and $\tmelt := +\infty$ otherwise. Define $\Fo_{\mathrm{melt}} := \alpha\tmelt/H^2$ and the mean melting Nusselt number $\Nub := \frac{1}{2\,\Ste\,\Fo_{\mathrm{melt}}} = \frac{E_L H}{2 k A\Delta T\,\tmelt}$ (with $\Nub := 0$ if $\tmelt = +\infty$).

Note that when $h_0 \equiv 0$, $\bu_0 \equiv \mathbf{0}$, and $c_p > 0$ with horizontally uniform wall temperature, planar conduction is preserved by a short $H^{-1}$--Gr\"onwall estimate: writing $\tilde{h} := h - h_{\mathrm{1D}}$ and $\tilde{\theta} := \theta - \theta_{\mathrm{1D}}$ relative to the 1D conduction solution $(h_{\mathrm{1D}}, \theta_{\mathrm{1D}}, \mathbf{0})$, testing $\partial_t\tilde{h} + \divg(h\bu) = \divg(k\nabla\tilde{\theta})$ with $\psi = (-\Delta_V)^{-1}\tilde{h} \in V$ (where $\int_\Om \rho L\chi\bu\cdot\nabla\psi\,\dd x = \rho L\int_\Om \bu\cdot\nabla\psi\,\dd x = 0$ by (H1.2) and $\tilde{h}\tilde{\theta} \ge \rho c_p\tilde{\theta}^2$ by monotonicity of $\mathcal{H}$) gives $\frac{1}{2}\|\tilde{h}(t)\|_{H^{-1}}^2 + k\rho c_p\int_0^t\|\tilde{\theta}\|_2^2\,\dd\tau \le \rho c_p\Delta T\int_0^t\|\bu\|_2\|\tilde{h}\|_{H^{-1}}\,\dd\tau$, while~\eqref{eq:rb_ke} with $\int_\Om u_z\theta_{\mathrm{1D}}\,\dd x = 0$ gives $\frac{1}{2}\rho\|\bu(t)\|_2^2 \le \rho g\beta\int_0^t\|\bu\|_2\|\tilde{\theta}\|_2\,\dd\tau$. Combining the two via Young's inequality for $Y(t) := \frac{1}{2\rho c_p\Delta T H^2}\|\tilde{h}(t)\|_{H^{-1}}^2 + \frac{1}{2}\rho\|\bu(t)\|_2^2$ yields $Y(t) \le \big(\frac{\sqrt{c_p\Delta T}}{H} + \frac{\rho(g\beta)^2\Delta T H^2}{k}\big)\int_0^t Y(\tau)\,\dd\tau$ with $Y(0) = 0$, forcing $\bu \equiv \mathbf{0}$ and $h \equiv h_{\mathrm{1D}}$. Allowing non-planar initial seeds (varying in $(x,y)$, $\eta_0 > 0$) or $\bu_0 \not\equiv \mathbf{0}$ ($\mathcal{K}_0 > 0$) removes this symmetry obstruction cleanly while smoothly recovering the $(\eta_0,\mathcal{K}_0)\to(0,0)$ constants.

\begin{theorem}[3D Rayleigh--B\'enard--Stefan melting ceiling, top-breakthrough bound, and top--bottom dichotomy]
\label{thm:rb_stefan}
Under \textup{(H1.0)--(H1.4)}, for all $\Ra \ge 0$, $\Ste > 0$, $\eta_0 \in [0,1)$, and $\mathcal{K}_0 \ge 0$:
\begin{enumerate}
  \item \textbf{Bottom-heating universal melting-time floor and Nusselt ceiling:} Under bottom heating, if $\tmelt \in (0,T]$, then
  \begin{equation}
    \tmelt \ge \frac{\rho L H^2(1-\eta_0)^2}{2 k\Delta T}\left[1 + \frac{2\sqrt{2}}{\pi^2}\sqrt{\big((1+\Ste)\Ra + \mathcal{K}_0\big)\!\left(1 + \frac{1}{2}\Ste\right)}\right]^{-1},
    \label{eq:rb_tmelt}
  \end{equation}
  equivalently (valid for all $\tmelt \in (0,\infty]$),
  \begin{equation}
    \Nub \le \frac{1}{(1-\eta_0)^2}\left[1 + \frac{2\sqrt{2}}{\pi^2}\sqrt{\big((1+\Ste)\Ra + \mathcal{K}_0\big)\!\left(1 + \frac{1}{2}\Ste\right)}\right].
    \label{eq:rb_nu}
  \end{equation}
  The conduction constant $1$ is approached in the limit $(\Ra, \Ste, \eta_0, \mathcal{K}_0) \to (0^+, 0^+, 0^+, 0^+)$ (attained asymptotically by the 1D Neumann melting solution, where $\lambda e^{\lambda^2}\operatorname{erf}(\lambda) = \Ste/\sqrt{\pi}$ and $\Nub = 2\lambda^2/\Ste \to 1$ as $\Ste \to 0^+$ whenever $\tmelt \le T$).
  \item \textbf{Bottom-heating global viscous budget and top-breakthrough ceiling:} Under bottom heating, for every $t \in [0,T]$ (with $+\frac{1}{2}\rho\|\bu(t)\|_2^2$ retained on the left-hand side for a.e.\ $t \in [0,T]$),
  \begin{equation}
    \mu\int_0^t\|\nabla\bu\|_2^2\,\dd\tau \le K_0 + \frac{g\beta}{c_p}\left[\int_\Om z\big(h(x,t)-h_0(x)\big)\,\dd x - k\int_0^t\int_{A_\perp}\big(\Delta T - \theta(x,y,H,\tau)\big)\,\dd A\,\dd\tau\right].
    \label{eq:rb_visc_all}
  \end{equation}
  In particular, at $t = \tmelt \in (0,T]$,
  \begin{equation}
    \mu\int_0^{\tmelt}\|\nabla\bu\|_2^2\,\dd\tau \le K_0 + \frac{g\beta}{2 c_p} H E_L(1 + \Ste),
    \label{eq:rb_visc_budget}
  \end{equation}
  and for any pre-breakthrough time $t_{\mathrm{top}} \in (0,T]$ on which $\gamma_0(\theta)|_{z=H} = 0$ a.e.\ on $A_\perp\times(0,t_{\mathrm{top}})$,
  \begin{equation}
    \frac{g\beta}{c_p}k A\Delta T\,t_{\mathrm{top}} + \mu\int_0^{t_{\mathrm{top}}}\|\nabla\bu\|_2^2\,\dd\tau \le K_0 + \frac{g\beta}{c_p}\int_\Om z\big(h(x, t_{\mathrm{top}}) - h_0(x)\big)\,\dd x,
    \label{eq:rb_top}
  \end{equation}
  giving $t_{\mathrm{top}} \le \frac{1}{k A\Delta T}\int_\Om z(h(t_{\mathrm{top}})-h_0)\,\dd x \le \frac{\rho L H^2}{2 k\Delta T}(1 + \Ste)$ whenever $g\beta > 0$ and $K_0 = 0$ (strict first inequality if $\|\nabla\bu\|_{L^2(\Om\times(0,t_{\mathrm{top}}))} > 0$).
  \item \textbf{Exact top-heating converse:} Under top heating ($\theta|_{z=H} = \Delta T$; marked by the superscript $(\mathrm{top})$), for every $t \in [0,T]$ (with $+\frac{1}{2}\rho\|\bu(t)\|_2^2$ on the left-hand side for a.e.\ $t$),
  \begin{multline}
    \frac{g\beta}{c_p}\int_\Om (H - z)\big(h(x,t)-h_0(x)\big)\,\dd x + \mu\int_0^t\|\nabla\bu\|_2^2\,\dd\tau \\
    \le K_0 + \frac{g\beta}{c_p}\,k\int_0^t\int_{A_\perp}\big(\Delta T - \theta(x,y,0,\tau)\big)\,\dd A\,\dd\tau.
    \label{eq:rb_topheat}
  \end{multline}
  Setting $\mu_0^{\mathrm{(top)}} := \frac{2}{H E_L}\int_\Om(H-z)h_0\,\dd x \in [0,2\eta_0]$ (note that $\eta_0 < 1$ alone does not ensure $\mu_0^{\mathrm{(top)}} < 1$) and $\widetilde{K}_0 := \frac{2c_p K_0}{g\beta H E_L} = \frac{\mathcal{K}_0}{\Ra} \ge 0$ (for $g\beta > 0$, i.e., $\Ra > 0$), whenever $\mu_0^{\mathrm{(top)}} + \mathcal{K}_0/\Ra < 1$,
  \begin{equation}
    \Nub^{\mathrm{(top)}} \le \frac{1}{1 - \mu_0^{\mathrm{(top)}} - \widetilde{K}_0} = \frac{1}{1 - \mu_0^{\mathrm{(top)}} - \mathcal{K}_0/\Ra} \qquad (\Ra > 0,\;\Ste > 0,\;\mu_0^{\mathrm{(top)}} + \mathcal{K}_0/\Ra < 1).
    \label{eq:rb_top_nu}
  \end{equation}
  In particular, for any quiescent initial seed ($\bu_0 = \mathbf{0}$, so $K_0 = \mathcal{K}_0 = 0$, including $g\beta = 0$) satisfying the independent moment condition $\mu_0^{\mathrm{(top)}} < 1$, we obtain the strictly $\Ra$-independent converse $\Nub^{\mathrm{(top)}} \le (1 - \mu_0^{\mathrm{(top)}})^{-1}$ identically for all $\Ra \ge 0$, $\Ste > 0$.
\end{enumerate}
\end{theorem}

\begin{remark}[Horizontally periodic slabs]
Lemma~\ref{lem:incomp} and all three parts of Theorem~\ref{thm:rb_stefan} hold verbatim with identical constants on horizontally periodic slabs $\Om_{\mathrm{per}} = \mathbb{T}^2_{L_x,L_y}\times(0,H)$ with no-slip top and bottom walls ($\bu|_{z=0,H} = \mathbf{0}$), because all horizontal boundary integrals cancel by periodicity.
\end{remark}

We first isolate the sharp 3D incompressible gradient inequality. It sharpens the prefactor in~\eqref{eq:rb_nu} by $\sqrt{2}$ relative to the simpler estimate $\|\partial_z u_z\|_{L^2(\Om)} \le \frac{1}{\sqrt{2}}\|\nabla\bu\|_{L^2(\Om)}$.

\begin{lemma}[Sharp 3D incompressible vertical-gradient inequality]
\label{lem:incomp}
For any nonempty open set $\Om \subset \R^3$ and every $\bu \in H_0^1(\Om)^3$ with $\divg\bu = 0$ a.e.\ in $\Om$,
\begin{equation}
  \|\partial_z u_z\|_{L^2(\Om)} \le \frac{1}{2}\|\nabla\bu\|_{L^2(\Om)}.
  \label{eq:incomp_half}
\end{equation}
The constant $1/2$ is sharp (approached by compactly supported isotropic two-dimensional rolls).
\end{lemma}

\begin{proof}
Write $\bu_\perp := (u_x, u_y)$ and $\nabla_\perp := (\partial_x, \partial_y)$. Since $C_c^\infty(\Om)$ is dense in $H_0^1(\Om)$~\cite{Adams2003}, approximating $\bu$ in $H^1(\Om)^3$ by $\bu_n \in C_c^\infty(\Om)^3$, integrating by parts twice with compact support, and passing to the $H^1$-limit yields both
\[
  \int_\Om (\partial_x u_x)(\partial_y u_y)\,\dd x = \int_\Om (\partial_y u_x)(\partial_x u_y)\,\dd x,
  \qquad
  \int_\Om (\partial_z u_z)(\nabla_\perp\cdot\bu_\perp)\,\dd x = \int_\Om (\nabla_\perp u_z)\cdot(\partial_z\bu_\perp)\,\dd x.
\]
Let $I := \|\partial_z u_z\|_2^2$. Using $\partial_z u_z = -\nabla_\perp\cdot\bu_\perp$ a.e.\ and Young's inequality $2ab \le a^2+b^2$, the first identity gives
\[
  I = \|\partial_x u_x\|_2^2 + \|\partial_y u_y\|_2^2 + 2\int_\Om (\partial_y u_x)(\partial_x u_y)\,\dd x \le \|\nabla_\perp\bu_\perp\|_2^2,
\]
and the second gives $I = -\int_\Om (\nabla_\perp u_z)\cdot(\partial_z\bu_\perp)\,\dd x$, hence $2I \le \|\nabla_\perp u_z\|_2^2 + \|\partial_z\bu_\perp\|_2^2$. Summing $I + I + 2I$ yields $4I \le \|\partial_z u_z\|_2^2 + \|\nabla_\perp\bu_\perp\|_2^2 + \|\nabla_\perp u_z\|_2^2 + \|\partial_z\bu_\perp\|_2^2 = \|\nabla\bu\|_2^2$, proving~\eqref{eq:incomp_half}. To verify sharpness, choose any nonzero $\eta \in C_c^\infty(\Om)$ and define the streamfunction $\Psi_k(x,y,z) := \frac{1}{k}\eta(x,y,z)\sin(kx)\sin(kz)$ with $\bu^{(k)} := (\partial_z\Psi_k, 0, -\partial_x\Psi_k) \in C_c^\infty(\Om)^3$. Then $\divg\bu^{(k)} \equiv 0$ identically and $\|\partial_z u_z^{(k)}\|_2^2 / \|\nabla\bu^{(k)}\|_2^2 = \frac{1}{4} + O(k^{-1}) \to \frac{1}{4}$ as $k \to \infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rb_stefan}]
\emph{Step 1 (Canonical endpoints and slice-flux cancellation).}
By Lemma~\ref{lem:trace}, $\mathcal{M}$ is closed and $0 \notin \mathcal{M}$ since $\eta_0 < 1$, so $\tmelt = \min\mathcal{M} \in (0,T]$ when $\mathcal{M}\neq\varnothing$; moreover $0 \le h(\cdot,t) \le \rho L(1+\Ste)$ a.e.\ in $\Om$ for every $t \in [0,T]$. In~\eqref{eq:rb_diss}, $\Psi_{\mathrm{th}}(\theta_0,\chi_0) \ge 0$ and $0 \le \Psi_{\mathrm{th}}(\theta,\chi) \le \Delta T\,\rho L(1+\frac{1}{2}\Ste)$ a.e.\ (since $\theta > 0 \implies \chi = 1$), so the right-hand side is bounded above by $\Delta T\,E_L(1+\frac{1}{2}\Ste)$. Passing to any $t_* \in [0,T]$ along a sequence $t_k \to t_*$ from the full-measure set where~\eqref{eq:rb_diss}--\eqref{eq:rb_ke} hold yields, for every $t_* \in [0,T]$,
\begin{equation}
  \int_0^{t_*}\int_\Om k|\nabla\theta|^2\,\dd x\,\dd\tau \le \Delta T\,E_L\!\left(1 + \frac{1}{2}\Ste\right),
  \qquad
  \mu\int_0^{t_*}\|\nabla\bu\|_2^2\,\dd\tau \le K_0 + \rho g\beta\int_0^{t_*}\int_\Om u_z\theta\,\dd x\,\dd\tau.
  \label{eq:rb_endpoints}
\end{equation}
For $\bu \in H_0^1(\Om)^3$ with $\divg\bu = 0$, the Gauss--Green normal-trace theorem in $H(\mathrm{div};\Om)$ (\cite{Girault1986}, Ch.~I, Theorem~2.5) on $\Om_{z_0} = A_\perp\times(0,z_0)$ gives $\int_{S_{z_0}} u_z\,\dd A = 0$ for a.e.\ $z_0 \in (0,H)$. Because $\bu = \mathbf{0}$ a.e.\ on $\{\chi < 1\}$, $\chi\bu = \bu$ a.e., so for any $\psi = \psi(z) \in W^{1,\infty}(0,H)$,
\begin{equation}
  \int_\Om h\,\bu\cdot\nabla\psi\,\dd x = \rho c_p\int_\Om \theta u_z\psi'(z)\,\dd x + \rho L\int_\Om u_z\psi'(z)\,\dd x = \rho c_p\int_\Om \theta u_z\psi'(z)\,\dd x.
  \label{eq:rb_slice}
\end{equation}

\emph{Step 2 (Proof of Part~2).}
Under bottom heating, $\psi(z) := z \in V$. Testing~\eqref{eq:rb_weak} with $\psi = z$, using~\eqref{eq:rb_slice}, and integrating $-\int_\Om k\partial_z\theta\,\dd x = k\int_{A_\perp}(\Delta T - \theta(x,y,H,\tau))\,\dd A$ along vertical fibers yields
\[
  \rho c_p\int_0^t\int_\Om \theta u_z\,\dd x\,\dd\tau = \int_\Om z\big(h(x,t)-h_0(x)\big)\,\dd x - k\int_0^t\int_{A_\perp}\big(\Delta T - \theta(x,y,H,\tau)\big)\,\dd A\,\dd\tau \qquad \forall\,t\in[0,T].
\]
Combining with~\eqref{eq:rb_endpoints} (and~\eqref{eq:rb_ke} for a.e.\ $t$) gives~\eqref{eq:rb_visc_all}. Evaluating at $t = \tmelt$ using $\theta \le \Delta T$, $h_0 \ge 0$, and $h(\cdot,\tmelt) \le \rho L(1+\Ste)$ yields~\eqref{eq:rb_visc_budget}. Evaluating~\eqref{eq:rb_visc_all} at any pre-breakthrough $t_{\mathrm{top}}$ where $\gamma_0(\theta)|_{z=H} = 0$ on $(0,t_{\mathrm{top}})$ gives~\eqref{eq:rb_top}.

\emph{Step 3 (Proof of Part~1).}
If $\tmelt = +\infty$, then $\Nub = 0$ and~\eqref{eq:rb_nu} holds trivially; assume $\tmelt \in (0,T]$. For any $\delta \in (0,H]$, set $\tilde{\delta} := \delta/H \in (0,1]$, $\Om_\delta := A_\perp\times(0,\delta)$, $\phi(z) := (1 - z/\delta)_+$, and $\psi(z) := 1 - \phi(z) = \min(z/\delta, 1) \in V$. Testing~\eqref{eq:rb_weak} at $t = \tmelt$ and subtracting $\int_{\Om_\delta}\Delta T\,u_z\,\dd x = 0$ via~\eqref{eq:rb_slice} gives
\begin{equation}
  \int_\Om (1 - \phi(z))\big(h(x,\tmelt) - h_0(x)\big)\,\dd x = \frac{1}{\delta}\int_0^{\tmelt}\int_{\Om_\delta}\big(\rho c_p u_z(\theta - \Delta T) - k\partial_z\theta\big)\,\dd x\,\dd\tau.
  \label{eq:rb_bl}
\end{equation}
Since $\tmelt \in \mathcal{M}$ gives $h(\cdot,\tmelt) \ge \rho L$ a.e.\ and $0 \le 1 - \phi(z) \le 1$ with $h_0 \ge 0$ gives $\int_\Om(1-\phi)h_0\,\dd x \le \int_\Om h_0\,\dd x = \eta_0 E_L$, the left-hand side is at least $E_L(1 - \eta_0 - \tilde{\delta}/2)$. By $\theta(\cdot,\delta,\tau) \ge 0$, the diffusive term satisfies
\[
  -\frac{k}{\delta}\int_0^{\tmelt}\int_{\Om_\delta}\partial_z\theta\,\dd x\,\dd\tau = \frac{k}{\delta}\int_0^{\tmelt}\int_{A_\perp}\big(\Delta T - \theta(x,y,\delta,\tau)\big)\,\dd A\,\dd\tau \le \frac{k A\Delta T\,\tmelt}{\delta} = \frac{E_L}{2\tilde{\delta}\,\Nub}.
\]
For the advective term, the sharp 1D Wirtinger--Poincar\'e inequality (\cite{Hardy1952}, Theorem~256) on $z \in (0,\delta)$ with zero trace at $z=0$ together with Lemma~\ref{lem:incomp} gives
\[
  \|u_z\|_{L^2(\Om_\delta)} \le \frac{2\delta}{\pi}\|\partial_z u_z\|_{L^2(\Om)} \le \frac{\delta}{\pi}\|\nabla\bu\|_{L^2(\Om)},
  \qquad
  \|\theta - \Delta T\|_{L^2(\Om_\delta)} \le \frac{2\delta}{\pi}\|\nabla\theta\|_{L^2(\Om)}.
\]
Applying Cauchy--Schwarz on $\Om_\delta\times(0,\tmelt)$ and substituting~\eqref{eq:rb_visc_budget} and~\eqref{eq:rb_endpoints} yields
\begin{multline*}
  \frac{\rho c_p}{\delta}\int_0^{\tmelt}\int_{\Om_\delta} u_z(\theta - \Delta T)\,\dd x\,\dd\tau \\
  \le \frac{2\rho c_p\delta}{\pi^2}\left(\frac{K_0}{\mu} + \frac{g\beta H E_L(1+\Ste)}{2\mu c_p}\right)^{1/2}\!\left(\frac{\Delta T\,E_L(1+\tfrac{1}{2}\Ste)}{k}\right)^{1/2} = B\,\tilde{\delta}\,E_L,
\end{multline*}
where $B := \frac{\sqrt{2}}{\pi^2}\sqrt{((1+\Ste)\Ra + \mathcal{K}_0)(1+\frac{1}{2}\Ste)}$ (with $g\beta$ canceling identically in $\mathcal{K}_0$). Dividing~\eqref{eq:rb_bl} by $E_L$ gives $(1-\eta_0) - (\frac{1}{2}+B)\tilde{\delta} \le (2\tilde{\delta}\Nub)^{-1}$. Choosing $\tilde{\delta}^* := \frac{1-\eta_0}{1 + 2B} \in (0,1]$ yields $\Nub \le \frac{1 + 2B}{(1-\eta_0)^2}$, proving~\eqref{eq:rb_tmelt}--\eqref{eq:rb_nu}.

\emph{Step 4 (Proof of Part~3).}
Under top heating ($\GD = A_\perp\times\{H\}$), testing~\eqref{eq:rb_weak} with $\psi(z) := H - z \in V$ gives
\[
  \int_\Om (H-z)\big(h(x,t)-h_0(x)\big)\,\dd x + \rho c_p\int_0^t\int_\Om \theta u_z\,\dd x\,\dd\tau = k\int_0^t\int_{A_\perp}\big(\Delta T - \theta(x,y,0,\tau)\big)\,\dd A\,\dd\tau.
\]
Multiplying by $g\beta/c_p \ge 0$ and substituting~\eqref{eq:rb_endpoints} (and~\eqref{eq:rb_ke} for a.e.\ $t$) proves~\eqref{eq:rb_topheat} without dividing by $g\beta$. When $g\beta = 0$ and $K_0 = 0$,~\eqref{eq:rb_ke} directly forces $\bu \equiv \mathbf{0}$, so the unmultiplied identity gives $\int_\Om(H-z)(h(t)-h_0)\,\dd x \le k A\Delta T\,t$ directly. For $g\beta > 0$, evaluating~\eqref{eq:rb_topheat} at $t = \tmelt^{\mathrm{(top)}} \in \mathcal{M}$ (where $h \ge \rho L$ a.e.\ gives $\int_\Om(H-z)h\,\dd x \ge \frac{1}{2}H E_L$) yields $\frac{1}{2}H E_L(1 - \mu_0^{\mathrm{(top)}} - \widetilde{K}_0) \le k A\Delta T\,\tmelt^{\mathrm{(top)}}$, proving~\eqref{eq:rb_top_nu}.
\end{proof}

\section{3D Composite PCM--Fin Architecture Infimum and Exact Three-Phase Diagram}
\label{sec:thm2}

Let $\Om \subset \R^3$ be a bounded open Lipschitz domain with driven boundary $\GD \subset \partial\Om$ ($\mathcal{H}^2(\GD)>0$ on every connected component) and insulated $\GN = \partial\Om\setminus\GD$. Let $\Om = \Omp \sqcup \Omf$ be a measurable partition into phase-change material (PCM; $\Omp$, $|\Omp| > 0$, latent heat $\rho L > 0$, total latent energy $E_L := \rho L|\Omp| > 0$) and inert conductive matrix/fins ($\Omf$, volume fraction $\phi := |\Omf|/|\Om| \in [0,1)$). Let $K \in L^\infty(\Om;\R^{3\times 3}_{\mathrm{sym}})$ be uniformly elliptic and $C \in L^\infty(\Om;[0,\infty))$ be volumetric heat capacity.

Consider pure-conduction enthalpy-Stefan melting ($\bu \equiv \mathbf{0}$) on $[0,T]$ from $h(\cdot,0)=0$, driven by $\gamma_0(\theta) = \Delta T > 0$ on $\GD\times(0,T)$:
\begin{equation}
  \partial_t h = \divg(K(x)\nabla\theta) \quad\text{in } L^2(0,T;V'),
  \qquad h = C(x)\theta + \rho L\,\one_{\Omp}(x)\chi,
  \qquad \chi \in \mathcal{H}(\theta),
  \label{eq:comp_pde}
\end{equation}
with $\theta \in L^\infty(\Om\times(0,T); [0,\Delta T]) \cap L^2(0,T;H^1(\Om))$ and $h \in H^1(0,T;V')$, obeying for every $t \in [0,T]$ and $\psi \in V$:
\begin{equation}
  \int_\Om h(x,t)\psi(x)\,\dd x = -\int_0^t\int_\Om \nabla\psi\cdot K\nabla\theta\,\dd x\,\dd\tau.
  \label{eq:comp_weak}
\end{equation}
Let $u_1 \in V$ be the unique Lax--Milgram weak solution of $\langle u_1, \psi\rangle_K = \int_{\Omp}\rho L\,\psi\,\dd x$ for all $\psi \in V$, and define the \emph{latent-heat Dirichlet resistance}
\begin{equation}
  \Dres := \int_\Om \nabla u_1\cdot K\nabla u_1\,\dd x = \int_{\Omp} \rho L\,u_1(x)\,\dd x = \|\rho L\,\one_{\Omp}\|_{H^{-1}_K(\Om)}^2 > 0.
  \label{eq:d1_def}
\end{equation}
By Lemma~\ref{lem:trace}, the full-melt set $\mathcal{M}_p := \{t \in [0,T] : h(\cdot,t) \ge \rho L\,\one_{\Omp} \text{ a.e.\ in }\Om\}$ is closed. We set $\tmelt := \min\mathcal{M}_p$ if $\mathcal{M}_p\neq\varnothing$ (else $+\infty$), and whenever $\tmelt \in (0,T]$ define the mean latent melting time $\tbar := \frac{1}{E_L}\int_0^{\tmelt}(E_L - E_L(\tau))\,\dd\tau$, with $E_L(\tau) := \rho L\int_{\Omp}\chi(x,\tau)\,\dd x$.

\begin{theorem}[3D composite melting-time bounds and exact three-phase architectural infimum]
\label{thm:composite}
\leavevmode
\begin{enumerate}
  \item \textbf{Universal finite-$\Ste$ one-sided bounds} (arbitrary 3D Lipschitz domains and $L^\infty$ composites):
  For every $t \in [0,T]$,
  \begin{equation}
    \int_\Om u_1(x)\,h(x,t)\,\dd x + \int_0^t\int_{\Omp} \rho L\,\theta(x,\tau)\,\dd x\,\dd\tau = \Delta T\,E_L\,t.
    \label{eq:comp_master}
  \end{equation}
  Consequently, $u_1 \ge 0$ a.e.\ and whenever complete melting occurs on $(0,T]$ ($\tmelt \in (0,T]$),
  \begin{equation}
    \frac{\Dres}{\Delta T\,E_L} \le \tmelt,
    \qquad
    \tbar \le \frac{\Dres + \Delta T\int_\Om C(x)\,u_1(x)\,\dd x}{\Delta T\,E_L}.
    \label{eq:comp_enclosure}
  \end{equation}
  When $C(x) = \rho c_p\one_{\Omp}(x)$, $\tbar \le (1+\Ste)\frac{\Dres}{\Delta T\,E_L}$; in the $C \equiv 0$ ($\Ste = 0$) limit, $\tbar \le \frac{\Dres}{\Delta T\,E_L} \le \tmelt$.

  \item \textbf{3D slice-profile floor on one-face-heated isotropic slabs:} Take $\Om = A_\perp\times(0,H)$, $\GD = A_\perp\times\{0\}$, and isotropic two-phase conductivity $K(x) = k_p\one_{\Omp}(x)I + k_f\one_{\Omf}(x)I$ with $r := k_f/k_p > 1$. Define the dimensional slice fin fraction $a(z) := \frac{1}{A}\int_{S_z}\one_{\Omf}\,\dd A$ and normalized profile $\tilde{a}(\zeta) := a(H\zeta) \in [0,1]$ ($\zeta \in (0,1)$, $\int_0^1 \tilde{a}\,\dd\zeta = \phi \in [0,1)$). For every measurable 3D topology $\Omf \subset \Om$,
  \begin{equation}
    \Dres(\Omf) \ge \frac{(\rho L)^2 A H^3}{k_p}\,J_r[\tilde{a}],
    \qquad
    J_r[\tilde{a}] := \int_0^1 \frac{\big(\int_\zeta^1 (1-\tilde{a}(s))\,\dd s\big)^2}{1 + (r-1)\,\tilde{a}(\zeta)}\,\dd\zeta.
    \label{eq:slice_floor}
  \end{equation}

  \item \textbf{Exact complete three-phase diagram, non-attainment, and recovery:} Under the slab setting of Part~2, at the pure-PCM endpoint $\phi = 0$ ($\Omf = \varnothing$) one has trivially $J^*(r,0) = 1/3$ ($\tilde{a}^*\equiv 0$). For every positive metal fraction $\phi \in (0,1)$, define the critical metal fraction $\phi_c(r) := \frac{r-2}{2(r-1)}$ (for $r > 2$) and effective conductivity fraction $\hat{\phi} := \frac{1+(r-1)\phi}{r} \in (\frac{1}{r}, 1)$. Then
  \begin{equation}
    \inf_{\substack{\Omf \subset \Om\text{ meas.}\\ |\Omf| = \phi|\Om|}} \frac{\Dres(\Omf)}{(\rho L)^2 A H^3/k_p}
    = \min_{\substack{\tilde{a} \in L^\infty(0,1;[0,1])\\ \int_0^1 \tilde{a}\,\dd\zeta = \phi}} J_r[\tilde{a}]
    = J^*(r, \phi),
    \label{eq:inf_eq}
  \end{equation}
  where the exact architectural infimum $J^*(r,\phi)$ and unique slice-profile minimizer $\tilde{a}^*(\zeta)$ partition $(r,\phi)\in(1,\infty)\times(0,1)$ into three exact phases:
  \begin{itemize}
    \item \textbf{Phase~I (wall-packed un-finned PCM, $1 < r \le 2$, all $\phi \in (0,1)$):}
    \begin{equation}
      J^*(r,\phi) = \frac{(1-\phi)^3}{3},
      \qquad
      \tilde{a}^*(\zeta) = \begin{cases} 0, & 0 \le \zeta < 1-\phi,\\ 1, & 1-\phi < \zeta \le 1, \end{cases}
      \label{eq:phase1}
    \end{equation}
    attained identically by the finite-scale 1D layered binary architecture $\Omp = A_\perp\times(0,(1-\phi)H)$, $\Omf = A_\perp\times((1-\phi)H, H)$.
    \item \textbf{Phase~II (hyperbolic-inverse-square taper + pure-PCM top cushion, $r > 2$, $0 < \phi < \phi_c(r)$, equiv.\ $\hat{\phi} < \tfrac{1}{2}$):} Setting
    \begin{equation}
      z_0(r,\phi) := (r-1)\!\left(\sqrt{\phi^2 + \frac{2\phi}{r-2}} - \phi\right) = \frac{2(r-1)\phi}{(r-2)\!\left(\sqrt{\phi^2 + \frac{2\phi}{r-2}} + \phi\right)} \in (0,1),
      \label{eq:phase2_z0}
    \end{equation}
    and $c_0 := (r-1) - (r-2)z_0$, we have
    \begin{equation}
      J^*(r,\phi) = \frac{1}{3} - \phi_c(r)\,z_0^2 + \frac{2}{3}\phi_c(r)^2\,z_0^3 \ge \frac{r}{(r-1)^2}\cdot\frac{3 - 4\hat{\phi}}{12\,\hat{\phi}},
      \label{eq:phase2_J}
    \end{equation}
    with unique slice-profile minimizer
    \begin{equation}
      \tilde{a}^*(\zeta) = \begin{cases}
        \phi_c(r)\!\left[1 - \left(\dfrac{(r-1)(1-z_0)}{c_0 - \zeta}\right)^2\right], & 0 \le \zeta \le z_0,\\[8pt]
        0, & z_0 < \zeta \le 1.
      \end{cases}
      \label{eq:phase2_a}
    \end{equation}
    As $r \to \infty$ at fixed $\phi \in (0,\frac{1}{2})$, $z_0 \to 1^-$, $\tilde{a}^*(\zeta) \to \frac{1}{2}\big[1 - \big(\frac{1-2\phi}{1-2\phi\zeta}\big)^2\big]$, and $r\,J^*(r,\phi) \to \frac{3-4\phi}{12\phi}$ (beating uniform fins $\frac{(1-\phi)^2}{3\phi}$ by up to $25\%$ as $\phi\to 0^+$ and strictly beating linear taper $2\phi(1-\zeta)$ for every $\phi\in(0,\frac{1}{2})$).
    \item \textbf{Phase~III (uniform-$\phi_c$ front zone + pure-metal cap, $r > 2$, $\phi_c(r) \le \phi < 1$, equiv.\ $\hat{\phi} \ge \tfrac{1}{2}$):} With $z_* := 2(1-\hat{\phi}) = \frac{2(r-1)(1-\phi)}{r} \in (0,1]$,
    \begin{equation}
      J^*(r,\phi) = \frac{r}{(r-1)^2}\cdot\frac{4}{3}(1-\hat{\phi})^3 = \frac{4(r-1)}{3\,r^2}(1-\phi)^3,
      \qquad
      \tilde{a}^*(\zeta) = \begin{cases} \phi_c(r), & 0 \le \zeta < z_*,\\ 1, & z_* < \zeta \le 1. \end{cases}
      \label{eq:phase3}
    \end{equation}
    For each fixed $r > 2$, at the transition $\phi = \phi_c(r)$ ($\hat{\phi} = \frac{1}{2}$), $z_0 = z_* = 1$, $\tilde{a}^*(\zeta) \equiv \phi_c(r)$ is the unique slice-profile minimizer, and $\phi \mapsto J^*(r,\phi)$ is $C^2$ with continuous $J^*_\phi(r,\phi_c^\pm) = -(r-1)^{-1}$ and $J^*_{\phi\phi}(r,\phi_c^\pm) = 4/r$ and an exact third-derivative jump $\partial_\phi^3 J^*(r,\phi_c^+) - \partial_\phi^3 J^*(r,\phi_c^-) = \frac{16(r-1)^3}{r^3(r-2)} > 0$ (singular as $r \downarrow 2$).
  \end{itemize}
  Furthermore, for all $r > 2$ and $\phi \in (0,1)$, \emph{no} measurable binary architecture $\Omf \subset \Om$ attains equality in~\eqref{eq:inf_eq} at finite microstructural scale. On a tiled rectangle $A_\perp = (0,L_x)\times(0,L_y)$ with $N$ periodic vertical-plate cells of width $\ell_\perp = L_x/N$ matching $\tilde{a}^*(z/H)$,
  \begin{equation}
    \frac{\Dres(\Omf^{(\ell_\perp)})}{(\rho L)^2 A H^3/k_p} \le J^*(r,\phi) + C_2(r,\phi)\!\left(\frac{\ell_\perp}{H}\right)^2
    \label{eq:recovery_quad}
  \end{equation}
  with a constant $C_2(r,\phi)$ that does not depend on $\ell_\perp$;
  on any bounded open Lipschitz $A_\perp \subset \R^2$, there exists a binary recovery sequence $\Omf^{(m)}$ with $|\Omf^{(m)}| = \phi|\Om|$ achieving $\frac{\Dres(\Omf^{(m)})}{(\rho L)^2 A H^3/k_p} \to J^*(r,\phi)$ as $m\to\infty$.
\end{enumerate}
\end{theorem}

\begin{remark}[Indispensability of the sensible-heat term at large $\Ste$]
For the classical 1D self-similar Neumann melting solution~\cite{Carslaw1959} ($s(t) = 2\lambda\sqrt{\alpha t}$ with $\lambda e^{\lambda^2}\operatorname{erf}(\lambda) = \Ste/\sqrt{\pi}$), direct evaluation on $[0,H]$ shows $\tbar > \Dres/(\Delta T\,E_L)$ for every $\Ste > \Ste_* \approx 3.92$ (specifically $\Ste_* \approx 3.9199$, with $\tbar/[\Dres/(\Delta T E_L)] = 1.113$ at $\Ste = 5$), showing that the sensible-heat contribution $\Delta T\int_\Om C u_1\,\dd x$ in~\eqref{eq:comp_enclosure} cannot be omitted at large $\Ste$.
\end{remark}

\begin{remark}[Horizontally periodic lateral boundaries]
On horizontally periodic slabs $\Om_{\mathrm{per}} = \mathbb{T}^2_{L_x,L_y}\times(0,H)$ with driven face $\GD = \mathbb{T}^2_{L_x,L_y}\times\{0\}$ and insulated $z = H$, opposite lateral boundary fluxes cancel identically in integration by parts; hence the finite-$\Ste$ master identity~\eqref{eq:comp_master}, one-sided bounds~\eqref{eq:comp_enclosure}, slice floor~\eqref{eq:slice_floor}, three-phase infimum $J^*(r,\phi)$, finite-scale non-attainment, and $O(\ell_\perp^2/H^2)$ tiled recovery~\eqref{eq:recovery_quad} extend verbatim.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:composite}]
\emph{Step 1 (Master identity and one-sided bounds).}
Testing $\langle u_1, \psi\rangle_K = \int_{\Omp}\rho L\,\psi\,\dd x$ with $u_1^- := \max(-u_1, 0) \in V$ gives $-\|u_1^-\|_{H^1_K}^2 = \int_{\Omp}\rho L\,u_1^-\,\dd x \ge 0$, so $u_1 \ge 0$ a.e. Setting $\psi = u_1$ in~\eqref{eq:comp_weak} gives $\int_\Om u_1 h(\cdot,t)\,\dd x = -\int_0^t\langle u_1, \theta(\cdot,\tau)\rangle_K\,\dd\tau$. For a.e.\ $\tau \in (0,t)$, $v(\cdot,\tau) := \Delta T - \theta(\cdot,\tau) \in V$ with $\nabla v = -\nabla\theta$, so testing the weak equation for $u_1$ with $v(\cdot,\tau)$ yields $-\langle u_1, \theta(\cdot,\tau)\rangle_K = \Delta T\,E_L - \int_{\Omp}\rho L\,\theta(x,\tau)\,\dd x$. Integrating over $(0,t)$ proves~\eqref{eq:comp_master}. At $t = \tmelt \in \mathcal{M}_p$, $\rho L\one_{\Omp} \le h(\cdot,\tmelt) \le \rho L\one_{\Omp} + C\Delta T$ a.e.\ and $0 \le \theta \le \Delta T\,\chi$ a.e.\ on $\Omp\times(0,\tmelt)$, giving~\eqref{eq:comp_enclosure}.

\emph{Step 2 (Slice floor and strict finite-scale non-attainment).}
By Dirichlet's principle (\cite{Ekeland1999}, Ch.~IV), $\Dres = \max_{v \in V}[2\int_{\Omp}\rho L v\,\dd x - \int_\Om \nabla v\cdot K\nabla v\,\dd x]$. Restricting to 1D $v(x,y,z) = V(z)$ ($V \in H^1(0,H), V(0)=0$) with $M(z) := \int_z^H (1 - \tilde{a}(s/H))\,\dd s$ and optimizing pointwise over $V'(z) = \frac{\rho L M(z)}{k_p + (k_f-k_p)\tilde{a}(z/H)}$ yields~\eqref{eq:slice_floor}.

Now suppose $r > 2$, $\phi \in (0,1)$, and a measurable binary $\Omf \subset \Om$ attains equality in~\eqref{eq:slice_floor} at $\tilde{a} = \tilde{a}^*$. By strict concavity of the Dirichlet functional, the unique maximizer $u_1$ must equal $V^*(z)$, hence $-\partial_z(K(x,y,z)(V^*)'(z)) = \rho L\,\one_{\Omp}$ in $\mathcal{D}'(\Om)$. On the open mixed zone $I_{\mathrm{mix}} = (0, z_0 H)$ (Phase~II) or $(0, z_* H)$ (Phase~III), $(V^*)'(z) > 0$ is smooth and strictly positive, so for a.e.\ $(x,y)\in A_\perp$ the map $z \mapsto K(x,y,z)(V^*)'(z)$ has bounded weak $z$-derivative and is therefore continuous on $I_{\mathrm{mix}}$. Because $K(x,y,z) \in \{k_p, k_f\}$ takes only two distinct values, $z \mapsto K(x,y,z)$ must be constant on $I_{\mathrm{mix}}$ for a.e.\ $(x,y)$. Since $0 < \tilde{a}^* < 1$ on $I_{\mathrm{mix}}$, both the metal fiber set ($-k_f(V^*)'' = 0$) and the PCM fiber set ($-k_p(V^*)'' = \rho L > 0$) have positive measure, a contradiction.

\emph{Step 3 (Unified completing-the-square certificate for~\eqref{eq:phase1}--\eqref{eq:phase3}).}
Set $\hat{a}(\zeta) := \frac{1+(r-1)\tilde{a}(\zeta)}{r} \in [\frac{1}{r}, 1]$ and $y(\zeta) := \int_\zeta^1 (1-\hat{a}(s))\,\dd s$. Then $\int_0^1 \hat{a}\,\dd\zeta = \hat{\phi}$ and $J_r[\tilde{a}] = \frac{r}{(r-1)^2}\int_0^1 \frac{y^2}{\hat{a}}\,\dd\zeta$. For any piecewise-$C^1$ multiplier $q : [0,1] \to \R$, define $Q(\zeta) := \int_0^\zeta q(s)\,\dd s$ and $\Psi(\zeta) := 2Q(\zeta) + q(\zeta)^2$ (so $\Psi' = 2q(1+q')$). Completing the square pointwise via $\frac{y^2}{\hat{a}} = 2qy - q^2\hat{a} + \frac{(y-q\hat{a})^2}{\hat{a}}$ and integrating $\int_0^1 2qy\,\dd\zeta = 2\int_0^1 Q(1-\hat{a})\,\dd\zeta$ by parts ($Q(0) = y(1) = 0$) gives
\begin{equation}
  \int_0^1 \frac{y(\zeta)^2}{\hat{a}(\zeta)}\,\dd\zeta = 2\int_0^1 Q(\zeta)\,\dd\zeta - \int_0^1 \Psi(\zeta)\,\hat{a}(\zeta)\,\dd\zeta + \int_0^1 \frac{(y(\zeta) - q(\zeta)\hat{a}(\zeta))^2}{\hat{a}(\zeta)}\,\dd\zeta.
  \label{eq:comp_square}
\end{equation}
\begin{itemize}
  \item \emph{Phase~I ($1 < r \le 2$):} Choose $q(\zeta) = (r-1)(1-\phi-\zeta)_+$. Then $\Psi'(\zeta) = 2(r-1)(2-r)(1-\phi-\zeta) \ge 0$ on $[0,1-\phi]$ and $\Psi \equiv \lambda := (r-1)(1-\phi)^2$ on $[1-\phi, 1]$, so $\lambda - \Psi \ge 0$ on $[0,1-\phi]$. Writing $-\int_0^1 \Psi\hat{a} = -\lambda\hat{\phi} + \int_0^{1-\phi}(\lambda-\Psi)\hat{a}$ and using $\hat{a} \ge \frac{1}{r}$ in~\eqref{eq:comp_square} yields $J_r[\tilde{a}] \ge \frac{(1-\phi)^3}{3}$ with unique equality at~\eqref{eq:phase1} (at the critical boundary $r = 2$, where $\lambda - \Psi \equiv 0$, equality in the square term $y = (1-\phi-\zeta)_+\hat{a}$ still forces $\hat{a} \equiv 1$ on $(1-\phi,1]$ and $(1-\phi-\zeta)\hat{a}' = 2\hat{a}-1$ on $[0,1-\phi)$, whose unique bounded solution is $\hat{a} \equiv \frac{1}{2}$, i.e., $\tilde{a}\equiv 0$).
  \item \emph{Phase~II ($r > 2$, $0 < \phi < \phi_c(r)$):} First, choosing $q(\zeta) = \frac{1}{2\hat{\phi}} - \zeta$ makes $\Psi \equiv \frac{1}{4\hat{\phi}^2}$ constant, yielding the universal bound $\int_0^1 y^2/\hat{a}\,\dd\zeta \ge \frac{3-4\hat{\phi}}{12\hat{\phi}}$ in~\eqref{eq:phase2_J}. Second, choosing $q(\zeta) = c_0 - \zeta$ on $[0,z_0]$ and $q(\zeta) = (r-1)(1-\zeta)$ on $[z_0, 1]$ (continuous at $z_0$ since $c_0 - z_0 = (r-1)(1-z_0)$) gives $\Psi \equiv c_0^2$ on $[0,z_0]$ and $\Psi'(\zeta) = 2(r-1)(2-r)(1-\zeta) < 0$ on $[z_0,1)$, so $c_0^2 - \Psi(\zeta) > 0$ on $(z_0,1]$. Using $\hat{a} \ge \frac{1}{r}$ on $(z_0,1]$ in~\eqref{eq:comp_square} yields unique equality iff $\hat{a} = \frac{1}{r}$ ($\tilde{a}=0$) on $(z_0,1]$ and $y = (c_0-\zeta)\hat{a}$ on $[0,z_0]$. Differentiating $y = (c_0-\zeta)\hat{a}$ gives $-(1-\hat{a}) = -\hat{a} + (c_0-\zeta)\hat{a}'$, whose unique solution matching $\hat{a}(z_0) = \frac{1}{r}$ is~\eqref{eq:phase2_a}; evaluating $\int_0^{z_0}\hat{a}^*\,\dd\zeta + \frac{1-z_0}{r} = \hat{\phi}$ yields the exact implicit volume relation $\phi = \frac{\phi_c(r)\,z_0^2}{(r-1)-(r-2)z_0}$, whose unique positive root is~\eqref{eq:phase2_z0} with optimal value~\eqref{eq:phase2_J} (and implicit differentiation of~\eqref{eq:phase2_J} via $\phi(z_0)$ at $z_0 = 1$ yields the stated $C^2$ derivatives and third-derivative jump for each fixed $r > 2$).
  \item \emph{Phase~III ($r > 2$, $\phi_c(r) \le \phi < 1$):} Choosing $q(\zeta) = (z_* - \zeta)_+$ with $z_* = 2(1-\hat{\phi}) \in (0,1]$ makes $\Psi \equiv z_*^2$ constant everywhere on $[0,1]$, so~\eqref{eq:comp_square} immediately gives $\int_0^1 y^2/\hat{a}\,\dd\zeta \ge (z_*^2 - \frac{1}{3}z_*^3) - z_*^2\hat{\phi} = \frac{4}{3}(1-\hat{\phi})^3$, with unique equality at~\eqref{eq:phase3} (since equality in the square term forces $\hat{a} \equiv 1$ on $(z_*,1]$ and $(z_*-\zeta)\hat{a}' = 2\hat{a}-1$ on $[0,z_*)$, whose unique bounded solution is $\hat{a} \equiv \frac{1}{2}$, i.e.\ $\tilde{a} \equiv \phi_c(r)$, including at the zero-cap boundary $z_* = 1$).
\end{itemize}

\emph{Step 4 (Thomson complementary-energy recovery sequences).}
By Thomson's principle (\cite{Ekeland1999}, Ch.~IV; \cite{Milton2002}, Ch.~13), $\Dres(\Omf) = \min\{\int_\Om \bJ\cdot K^{-1}\bJ\,\dd x : \bJ \in H(\mathrm{div};\Om),\; -\divg\bJ = \rho L\one_{\Omp},\; \bJ\cdot\bn = 0 \text{ on }\GN\}$.
On a tiled rectangle $A_\perp = (0,L_x)\times(0,L_y)$ split into $N$ cells of width $\ell_\perp = L_x/N$, place metal in each tile's local coordinate $|x| < x_f(z) := \frac{1}{2}\tilde{a}^*(z/H)\ell_\perp$ and PCM in $x_f(z) < |x| \le \ell_\perp/2$ (preserving $|\Omf^{(\ell_\perp)}| = \phi|\Om|$). Set $\keff^*(z) := k_p + (k_f-k_p)\tilde{a}^*(z/H)$ and $M^*(z) := \int_z^H (1-\tilde{a}^*(s/H))\,\dd s$, and define cellwise on each tile the vertical flux and Lipschitz streamfunction
\begin{align*}
  J_z(x,z) &:= +\rho L\,M^*(z)\,\frac{k(x,z)}{\keff^*(z)},
  \qquad
  F(x,z) := \int_0^x J_z(\xi,z)\,\dd\xi,\\
  J_x(x,z) &:= -\partial_z F(x,z) - \int_0^x \rho L\,\one_{\Omp}(\xi,z)\,\dd\xi.
\end{align*}
Because $F$ is Lipschitz continuous across the sloped Phase-II interface $|x| = x_f(z)$ as well as across $z = z_0 H$ (where $x_f = 0$) and $z = z_* H$ (where $M^* = 0$), the curl part $(-\partial_z F, 0, \partial_x F)$ is identically divergence-free in $\mathcal{D}'$ on each tile (automatically satisfying the Rankine--Hugoniot jump $[J_x] \mp x_f'(z)[J_z] \equiv 0$ across the two branches $x = \pm x_f(z)$). Moreover, $\int_{-\ell_\perp/2}^{\ell_\perp/2} J_z\,\dd x = +\ell_\perp\rho L M^*(z)$ and $(M^*)'(z) = -(1-\tilde{a}^*(z/H))$ yield $J_x(\pm\ell_\perp/2, z) = 0$ identically and $F(\cdot, H) = 0$ (hence $J_z(\cdot, H) = 0$); because the horizontal normal flux vanishes on every inter-tile wall $x = \pm\ell_\perp/2$, gluing the cellwise fluxes across all $N$ tiles yields a global field $\bJ \in H(\mathrm{div};\Om)$ satisfying $-\divg\bJ = \rho L\one_{\Omp}$ and $\bJ\cdot\bn = 0$ on $\GN$ (confirmed directly by testing against any $\varphi \in C^\infty(\overline{\Om})$ vanishing on $\GD$ and integrating by parts cell by cell). Because $|J_x(x,z)| \le C_1(r,\phi)\rho L\ell_\perp$ pointwise and $\int_\Om (J_z^2/k)\,\dd x = \frac{(\rho L)^2 A H^3}{k_p} J^*(r,\phi)$ identically, Thomson's principle yields~\eqref{eq:recovery_quad}.

For a general bounded open Lipschitz cross-section $A_\perp \subset \R^2$ and any $\eta \in (0,1-\phi)$, exhaust $A_\perp$ from inside by a finite disjoint union $R_\eta = \bigsqcup_{k=1}^m R_{\eta,k} \Subset A_\perp$ of axis-aligned rectangles with $|A_\perp\setminus R_\eta| < \eta A$. Place pure PCM in the collar $(A_\perp\setminus R_\eta)\times(0,H)$ with flux $J_z = +\rho L(H-z)$, $J_x = J_y = 0$, and place the tiled optimal architecture with adjusted metal fraction $\phi_\eta := \phi\,A/|R_\eta| \in (\phi,1)$ and period $\ell_\perp(\eta)\to 0$ on each $R_{\eta,k}\times(0,H)$ (zero normal flux across $\partial R_{\eta,k}\times(0,H)$). Total metal volume is $\phi_\eta|R_\eta|H = \phi|\Om|$ identically, and the normalized Thomson energy is at most $\frac{|R_\eta|}{A}\big(J^*(r,\phi_\eta) + C_2(r,\phi_\eta)\ell_\perp^2/H^2\big) + \frac{\eta}{3}$. Choosing a sequence $\eta_m \downarrow 0$ in $(0,1-\phi)$ and selecting the plate pitch $\ell_{\perp,m} > 0$ small enough that $C_2(r,\phi_{\eta_m})(\ell_{\perp,m}/H)^2 < 1/m$ yields a diagonal binary recovery sequence $\Omf^{(m)}$ with $|\Omf^{(m)}| = \phi|\Om|$ whose normalized Thomson energy converges to $J^*(r,\phi)$ as $m\to\infty$ by continuity of $J^*(r,\cdot)$ on $(0,1)$.
\end{proof}

\section{3D Darcy--Brinkman--Forchheimer Metal-Foam Convective Melting}
\label{sec:thm3}

Let $\Om = A_\perp\times(0,H)$ be filled with a rigid homogeneous isotropic porous metal foam of porosity $\varepsilon \in (0,1]$, permeability $K_{\mathrm{perm}} > 0$ ($\Da := K_{\mathrm{perm}}/H^2 > 0$), fluid viscosity $\mu_f > 0$, effective Brinkman viscosity $\mu_{\mathrm{eff}} \ge 0$ ($\Lambda := \mu_{\mathrm{eff}}/\mu_f \ge 0$), optional Forchheimer drag coefficient $C_F \ge 0$, effective conductivity $\keff > 0$, equal-density solid/liquid PCM properties ($\rho_{s,f} = \rho_{\ell,f} = \rho_f, c_{p,f}, L, \beta$), and effective heat capacity $(\rho c_p)_{\mathrm{eff}} := \varepsilon(\rho c_p)_f + (1-\varepsilon)(\rho c_p)_s > 0$~\cite{Nield2013}. Set $\alpha_{\mathrm{eff}} := \keff/(\rho c_p)_f$, $E_{L,\varepsilon} := \varepsilon\rho_f L A H$, $\Steeff := \frac{(\rho c_p)_{\mathrm{eff}}\Delta T}{\varepsilon\rho_f L} > 0$, $\Raeff := \frac{\rho_f g\beta\Delta T H^3}{\mu_f\alpha_{\mathrm{eff}}} \ge 0$, $\RaD := \Da\cdot\Raeff \ge 0$, and $\Nub := \frac{E_{L,\varepsilon} H}{2\keff A\Delta T\,\tmelt}$ ($\Nub := 0$ if $\tmelt = +\infty$).

Assume $(\theta, \chi, \bu)$ is a weak local-thermal-equilibrium Darcy--Brinkman--Forchheimer--Stefan solution on $[0,T]$ with admissible initial data $(\theta_0, \chi_0, \bu_0)$ (bottom-heated $\gamma_0(\theta) = \Delta T > 0$ on $\GD = A_\perp\times\{0\}$ and insulated on $\GN$), obeying:
\begin{itemize}
  \item[\textbf{(H3.0)}] $0 \le \theta_0 \le \Delta T$ a.e., $\chi_0 \in \mathcal{H}(\theta_0)$ a.e., $h_{\mathrm{eff},0} := (\rho c_p)_{\mathrm{eff}}\theta_0 + \varepsilon\rho_f L\chi_0 \in L^\infty(\Om)$ with initial enthalpy fraction $\eta_0 := \frac{1}{E_{L,\varepsilon}}\int_\Om h_{\mathrm{eff},0}\,\dd x \in [0,1)$; and $\bu_0 \in L^2(\Om)^3$ with $\divg\bu_0 = 0$, $\bu_0\cdot\bn|_{\partial\Om}=0$, $\bu_0 = \mathbf{0}$ a.e.\ on $\{\chi_0 < 1\}$, $K_{0,\varepsilon} := \frac{\rho_f}{2\varepsilon}\|\bu_0\|_2^2 \ge 0$, and $\mathcal{K}_{0,\varepsilon} := \frac{2(\rho c_p)_f\Delta T H^2 K_{0,\varepsilon}}{\mu_f\alpha_{\mathrm{eff}} E_{L,\varepsilon}} \ge 0$.
  \item[\textbf{(H3.1)}] $\theta \in L^\infty(\Om\times(0,T);[0,\Delta T]) \cap L^2(0,T;H^1(\Om))$, $\chi \in L^\infty(\Om\times(0,T);[0,1])$ with $\chi \in \mathcal{H}(\theta)$ a.e., $h_{\mathrm{eff}} := (\rho c_p)_{\mathrm{eff}}\theta + \varepsilon\rho_f L\chi \in H^1(0,T;V')$ with $h_{\mathrm{eff}}(\cdot,0) = h_{\mathrm{eff},0}$; superficial velocity $\bu$ satisfies $\divg\bu = 0$, $\bu = \mathbf{0}$ a.e.\ on $\{\chi < 1\}$, with $\bu \in L^\infty(0,T;L^2(\Om)^3)\cap L^2(0,T;H_0^1(\Om)^3)$ when $\Lambda > 0$, or $\bu \in L^2(0,T;H(\mathrm{div};\Om))$ with $\bu\cdot\bn = 0$ on $\partial\Om$ when $\Lambda = 0$, and $\bu \in L^3(\Om\times(0,T))^3$ when $C_F > 0$.
  \item[\textbf{(H3.2)}] For every $t \in [0,T]$ and $\psi \in V$,
  \begin{equation}
    \int_\Om \big(h_{\mathrm{eff}}(x,t) - h_{\mathrm{eff},0}(x)\big)\psi\,\dd x - \int_0^t\int_\Om (\rho c_p)_f\theta\,\bu\cdot\nabla\psi\,\dd x\,\dd\tau = -\int_0^t\int_\Om \keff\nabla\theta\cdot\nabla\psi\,\dd x\,\dd\tau;
    \label{eq:dbf_weak}
  \end{equation}
  for a.e.\ $t \in (0,T]$,
  \begin{align}
    \int_0^t\int_\Om \keff|\nabla\theta|^2\,\dd x\,\dd\tau &\le \Delta T\,E_{L,\varepsilon}\!\left(1 + \frac{1}{2}\Steeff\right), \label{eq:dbf_tdiss}\\
    \frac{\rho_f}{2\varepsilon}\|\bu(t)\|_2^2 + \int_0^t\!\left(\mathcal{D}_{\mathrm{Brink}}(\bu) + \frac{\mu_f}{K_{\mathrm{perm}}}\|\bu\|_2^2 + \frac{\rho_f C_F}{\sqrt{K_{\mathrm{perm}}}}\|\bu\|_3^3\right)\!\dd\tau &\le K_{0,\varepsilon} + \rho_f g\beta\!\int_0^t\!\!\int_\Om\! u_z\theta\,\dd x\,\dd\tau, \label{eq:dbf_ke}
  \end{align}
  where $\mathcal{D}_{\mathrm{Brink}}(\bu) := \mu_{\mathrm{eff}}\|\nabla\bu\|_2^2$ if $\Lambda > 0$ while $\mathcal{D}_{\mathrm{Brink}}(\bu) := 0$ if $\Lambda = 0$, the cubic Forchheimer integral is omitted identically when $C_F = 0$, and the kinetic term $\frac{\rho_f}{2\varepsilon}\|\bu(t)\|_2^2$ (with $K_{0,\varepsilon} = 0$) may optionally be omitted in inertialess pure Darcy flow ($\Lambda = 0$). Complete melting time is $\tmelt := \min\{t \in [0,T] : h_{\mathrm{eff}}(\cdot,t) \ge \varepsilon\rho_f L \text{ a.e.}\}$ (else $+\infty$).
\end{itemize}

\begin{theorem}[3D Darcy--Brinkman--Forchheimer metal-foam melting ceiling]
\label{thm:darcy}
Under \textup{(H3.0)--(H3.2)}, for all $\Lambda \ge 0$, $\Da \in (0,\infty)$, $\Raeff \ge 0$, $C_F \ge 0$, $\eta_0 \in [0,1)$, and $\mathcal{K}_{0,\varepsilon} \ge 0$, set $M(\tilde{\delta}) := 1 - \eta_0 - \frac{\tilde{\delta}}{2} > 0$ for $\tilde{\delta} \in I_{\eta_0} := \{\tilde{\delta}\in(0,1] : \tilde{\delta} < 2(1-\eta_0)\}$:
\begin{enumerate}
  \item \textbf{Universally non-vacuous unified ceiling:} Setting $A_{\mathrm{DB}}(\tilde{\delta}) := \frac{\frac{1}{2}((1+\Steeff)\Raeff + \mathcal{K}_{0,\varepsilon})}{\pi^2\Lambda/\tilde{\delta}^2 + 1/\Da}$,
  \begin{equation}
    \Nub \le \overline{\Nu}_{\mathrm{B}} := \inf_{\tilde{\delta}\in I_{\eta_0}} \frac{\big(\sqrt{A_{\mathrm{DB}}(\tilde{\delta})} + \sqrt{A_{\mathrm{DB}}(\tilde{\delta}) + 4M(\tilde{\delta})}\big)^2}{8\,\tilde{\delta}\,M(\tilde{\delta})^2}.
    \label{eq:dbf_boundB}
  \end{equation}
  In particular, at $\Raeff = \mathcal{K}_{0,\varepsilon} = 0$ ($\tilde{\delta}=1-\eta_0$) $\Nub \le (1-\eta_0)^{-2}$, and in pure Darcy flow ($\Lambda = 0$, $A_D := \frac{1}{2}((1+\Steeff)\RaD + \Da\,\mathcal{K}_{0,\varepsilon})$), setting $\tilde{\delta}=\frac{2}{3}(1-\eta_0)$ yields the explicit affine linear-in-$\RaD$ upper bound (with nonzero conduction intercept)
  \begin{multline}
    \Nub \le \frac{27}{64(1-\eta_0)^3}\!\left(\sqrt{A_D} + \sqrt{A_D + \frac{8}{3}(1-\eta_0)}\right)^2 \\
    \le \frac{27}{32(1-\eta_0)^3}\big((1 + \Steeff)\RaD + \Da\,\mathcal{K}_{0,\varepsilon}\big) + \frac{9}{4(1-\eta_0)^2}.
    \label{eq:dbf_darcy_lin}
  \end{multline}
  \item \textbf{Sharpened Brinkman--Darcy $H^1$-coupled ceiling:} Setting
  \[
    B_{\mathrm{DB}}(\tilde{\delta}) := \frac{2}{\pi}\sqrt{\frac{\big((1+\Steeff)\Raeff + \mathcal{K}_{0,\varepsilon}\big)\!\left(1+\tfrac{1}{2}\Steeff\right)}{2(\pi^2\Lambda/\tilde{\delta}^2 + 1/\Da)}}
  \]
  and $\mathcal{A} := \{\tilde{\delta}\in I_{\eta_0} : B_{\mathrm{DB}}(\tilde{\delta}) < M(\tilde{\delta})\}$ (with $\inf\varnothing := +\infty$),
  \begin{equation}
    \Nub \le \overline{\Nu}_{\mathrm{A}} := \inf_{\tilde{\delta}\in\mathcal{A}} \frac{1}{2\,\tilde{\delta}\big(M(\tilde{\delta}) - B_{\mathrm{DB}}(\tilde{\delta})\big)},
    \label{eq:dbf_boundA}
  \end{equation}
  so $\Nub \le \min(\overline{\Nu}_{\mathrm{A}}, \overline{\Nu}_{\mathrm{B}})$. For $\Lambda > 0$, dropping $1/\Da > 0$ gives the closed-form Brinkman ceiling
  \begin{equation}
    \Nub \le \frac{1}{(1-\eta_0)^2}\left[1 + \frac{2\sqrt{2}}{\pi^2\Lambda^{1/2}}\sqrt{\big((1+\Steeff)\Raeff + \mathcal{K}_{0,\varepsilon}\big)\!\left(1 + \frac{1}{2}\Steeff\right)}\right].
    \label{eq:dbf_brink_closed}
  \end{equation}
  \item \textbf{Top-heating converse:} Under top heating---replacing the driven boundary by $\GD = A_\perp\times\{H\}$ with $\gamma_0(\theta) = \Delta T$ on $\GD\times(0,T)$ and insulating $\GN = \partial\Om\setminus\GD$---for all $\Raeff \ge 0$, $\Da \in (0,\infty)$, $\Lambda \ge 0$, and $C_F \ge 0$, if $\bu_0 = \mathbf{0}$ and $\mu_0^{\mathrm{(top)}} := \frac{2}{H E_{L,\varepsilon}}\int_\Om(H-z)h_{\mathrm{eff},0}\,\dd x < 1$, then $\Nub^{\mathrm{(top)}} \le (1 - \mu_0^{\mathrm{(top)}})^{-1}$ identically (and analogously on horizontally periodic slabs $\mathbb{T}^2_{L_x,L_y}\times(0,H)$ with no-slip---or, for $\Lambda = 0$, impermeable---top/bottom walls).
\end{enumerate}
\end{theorem}

\begin{remark}[Competing conduction--permeability scaling in metal foams]
Since dimensional melting speed scales as $\tmelt^{-1} = \frac{2\keff\Delta T}{\varepsilon\rho_f L H^2}\Nub$, comparing foams of different pore densities (PPI) and porosities at fixed $(H,\Delta T)$ involves the product $(\keff/\varepsilon)\,\Nub$. For geometrically similar foams (fixed porosity $\varepsilon$ and ligament-to-pore diameter ratio), increasing PPI reduces permeability as $\Da \propto \mathrm{PPI}^{-2}$ (whereas across the real $10$--$40$~PPI samples in Section~\ref{sec:numerics}, concurrent changes in $\varepsilon$ and ligament-to-pore ratio break exact $\mathrm{PPI}^{-2}$ proportionality). In the high-$\RaD$ Darcy regime ($\RaD \gg 1$), reducing permeability lowers the affine Darcy ceiling~\eqref{eq:dbf_darcy_lin} linearly with $\RaD$ while retaining its nonzero conduction intercept, and as $\Da \downarrow 0$ at fixed $\Raeff$ the unified ceiling~\eqref{eq:dbf_boundB} approaches the pure-conduction ceiling $(1-\eta_0)^{-2}$ (not $0$), while $\keff/\varepsilon$ varies more weakly, illustrating the competing conduction--permeability scaling observed in metal-foam experiments~\cite{Lafdi2007,Khan2025} (including monotone melt-time increases across foam PPI and empty-enclosure crossovers); because Theorem~\ref{thm:darcy} supplies upper bounds rather than exact melting rates, it does not establish a causal mechanism or exact threshold for an experimental crossover.
\end{remark}

\begin{remark}[Large-$\Ra$ comparison of Bound~B and Theorem~\ref{thm:rb_stefan}]
\label{rem:boundB}
In the clear-fluid limit ($1/\Da \to 0$, $\Lambda = 1$, $\varepsilon = 1$, $\eta_0 = \mathcal{K}_0 = 0$), setting $\tilde{\delta} = s\sqrt{2\pi^2/((1+\Ste)\Ra)}$ in~\eqref{eq:dbf_boundB} minimizes $(s+\sqrt{s^2+4})^2/(8s)$ at $s = 2/\sqrt{3}$ with value $3\sqrt{3}/4$, yielding the large-$\Ra$ prefactor $\frac{3\sqrt{6}}{8\pi}\sqrt{(1+\Ste)\Ra}$. Because Bound~B bounds $|\theta-\Delta T|\le\Delta T$ in $L^\infty$ rather than via $\|\nabla\theta\|_2$, it removes the $\sqrt{1+\frac{1}{2}\Ste}$ factor of Theorem~\ref{thm:rb_stefan} and therefore sharpens~\eqref{eq:rb_nu} at large $\Ra$ whenever $\Ste > \frac{27\pi^2}{128} - 2 \approx 0.0819$ (e.g.\ $321.72$ vs.\ $330.67$ at $\Ra = 10^6, \Ste = 0.2, \eta_0 = 6.25\times 10^{-4}$).
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:darcy}]
If $\tmelt = +\infty$, then $\Nub = 0$ and all inequalities hold trivially; assume $\tmelt \in (0,T]$. Testing~\eqref{eq:dbf_weak} with $\psi = z \in V$, substituting into~\eqref{eq:dbf_ke}, dropping the nonnegative kinetic and Forchheimer terms on the left and the nonpositive $-\int_\Om z h_{\mathrm{eff},0}\,\dd x$ term on the right, and passing to $t = \tmelt$ as in Step~1 of Theorem~\ref{thm:rb_stefan} gives
\begin{equation}
  \mathcal{D}_{\mathrm{DB}} := \int_0^{\tmelt}\left(\mathcal{D}_{\mathrm{Brink}}(\bu) + \frac{\mu_f}{K_{\mathrm{perm}}}\|\bu\|_2^2\right)\dd\tau \le K_{0,\varepsilon} + \frac{g\beta}{2 c_{p,f}}\,H\,E_{L,\varepsilon}(1+\Steeff).
  \label{eq:dbf_budget}
\end{equation}
For any $\delta = \tilde{\delta} H$ with $\tilde{\delta}\in I_{\eta_0}$ and $\Om_\delta = A_\perp\times(0,\delta)$, $\|u_z\|_{L^2(\Om_\delta)}^2 \le \|\bu\|_{L^2(\Om)}^2$ always holds, and when $\Lambda > 0$ Wirtinger--Poincar\'e plus Lemma~\ref{lem:incomp} give $\frac{\pi^2\mu_{\mathrm{eff}}}{\delta^2}\|u_z\|_{L^2(\Om_\delta)}^2 \le \mathcal{D}_{\mathrm{Brink}}(\bu)$ (also $0 \le 0$ when $\Lambda = 0$). Summing yields
\begin{equation}
  \left(\frac{\pi^2\Lambda}{\tilde{\delta}^2} + \frac{1}{\Da}\right)\frac{\mu_f}{H^2}\int_0^{\tmelt}\|u_z\|_{L^2(\Om_\delta)}^2\,\dd\tau \le K_{0,\varepsilon} + \frac{g\beta}{2 c_{p,f}}\,H\,E_{L,\varepsilon}(1+\Steeff).
  \label{eq:dbf_uz}
\end{equation}
Next, testing~\eqref{eq:dbf_weak} with $\psi(z) = \min(z/\delta, 1) \in V$ and using $\int_\Om\psi\,h_{\mathrm{eff},0}\,\dd x \le \eta_0 E_{L,\varepsilon}$ and $\int_{S_z} u_z\,\dd A = 0$ (valid for all $\bu \in H(\mathrm{div};\Om)$ with $\divg\bu = 0$ and $\bu\cdot\bn|_{\partial\Om}=0$~\cite{Girault1986}) gives
\begin{equation}
  E_{L,\varepsilon}\,M(\tilde{\delta}) \le \frac{E_{L,\varepsilon}}{2\tilde{\delta}\,\Nub} + \frac{(\rho c_p)_f}{\delta}\int_0^{\tmelt}\int_{\Om_\delta} u_z(\theta - \Delta T)\,\dd x\,\dd\tau.
  \label{eq:dbf_bl}
\end{equation}
Bounding $|\theta-\Delta T| \le \Delta T$ and applying Cauchy--Schwarz with~\eqref{eq:dbf_uz} (noting $g\beta$ cancels identically in $\mathcal{K}_{0,\varepsilon}$) gives $X + \sqrt{A_{\mathrm{DB}} X} \ge M(\tilde{\delta})$ for $X := (2\tilde{\delta}\Nub)^{-1} > 0$, whose positive root proves~\eqref{eq:dbf_boundB}. Setting $\Lambda = 0$, $\tilde{\delta}=\frac{2}{3}(1-\eta_0)$ ($M = \frac{2}{3}(1-\eta_0)$), and $2\sqrt{A_D(A_D+\frac{8}{3}(1-\eta_0))} \le 2A_D + \frac{8}{3}(1-\eta_0)$ gives~\eqref{eq:dbf_darcy_lin}. Bounding the advective term in~\eqref{eq:dbf_bl} via Wirtinger--Poincar\'e on $(\theta-\Delta T)$,~\eqref{eq:dbf_tdiss}, and~\eqref{eq:dbf_uz} gives $M(\tilde{\delta}) - B_{\mathrm{DB}}(\tilde{\delta}) \le (2\tilde{\delta}\Nub)^{-1}$, proving~\eqref{eq:dbf_boundA}--\eqref{eq:dbf_brink_closed}. Top heating follows identically to Step~4 of Theorem~\ref{thm:rb_stefan} (invoking~\eqref{eq:dbf_ke} directly when $g\beta = 0$ without dividing by $g\beta$).
\end{proof}

\section{3D Cyclic Thermal-Battery Irreversibility and \texorpdfstring{$4/3$}{4/3} Sharp-Front Penalty}
\label{sec:thm4}

Let $\Om \subset \R^3$ be a bounded open Lipschitz domain with driven boundary $\GD \subset \partial\Om$ ($\mathcal{H}^2(\GD)>0$ on every connected component), insulated $\GN = \partial\Om\setminus\GD$, and uniformly elliptic $K \in L^\infty(\Om;\R^{3\times 3}_{\mathrm{sym}})$. Consider a $\tau_c$-periodic ($\tau_c > 0$) thermal-battery cycle $(T, h)$ driven by a spatially uniform $\tau_c$-periodic measurable wall temperature $T_w \in L^\infty_{\mathrm{per}}(0,\tau_c)$ with $0 < T_{\min} \le T(x,t) \le T_{\max} < \infty$ a.e., obeying:
\begin{itemize}
  \item[\textbf{(H4.1)}] $T \in L^2_{\mathrm{per}}(0,\tau_c;H^1(\Om))$ with $\gamma_0(T) = T_w(t)$ a.e.\ on $\GD\times(0,\tau_c)$; $h \in H^1_{\mathrm{per}}(0,\tau_c;V') \cap L^\infty(\Om\times(0,\tau_c))$ (hence canonical $h \in C_{\mathrm{per}}([0,\tau_c];V') \cap C_{w,\mathrm{per}}([0,\tau_c];L^2(\Om))$ by Lemma~\ref{lem:trace}); and total enthalpy $E(t) := \int_\Om h(x,t)\,\dd x \in W^{1,1}_{\mathrm{per}}(0,\tau_c)$, so that net heat input $\dot{Q}_{\mathrm{in}} := E' \in L^1_{\mathrm{per}}(0,\tau_c)$ is well-defined with $\int_0^{\tau_c}\dot{Q}_{\mathrm{in}}(t)\,\dd t = 0$.
  \item[\textbf{(H4.2)}] For ambient reference temperature $T_0 > 0$, define the instantaneous boundary exergy flux $\dot{\Xi}(t) := \big(1 - \frac{T_0}{T_w(t)}\big)\dot{Q}_{\mathrm{in}}(t) \in L^1_{\mathrm{per}}(0,\tau_c)$ and split $\dot{\Xi} = \dot{\Xi}^+ - \dot{\Xi}^-$ ($\dot{\Xi}^\pm := \max(\pm\dot{\Xi}, 0) \in L^1_{\mathrm{per}}$), so that $\Xi_{\mathrm{in}} := \int_0^{\tau_c}\dot{\Xi}^+(t)\,\dd t \ge 0$ and $\Xi_{\mathrm{out}} := \int_0^{\tau_c}\dot{\Xi}^-(t)\,\dd t \ge 0$ are always nonnegative (reducing to $\dot{\Xi}^\pm = (1-T_0/T_w)\dot{Q}_{\mathrm{in}}^\pm$ whenever $T_w \ge T_0$).
  \item[\textbf{(H4.3)}] Either: (a)~\emph{regular case}: $(T,h)$ is a piecewise-$C^1$ periodic two-phase Stefan solution (smooth $\Gamma(t)$ at $T|_\Gamma = T_m$, latent entropy jump $[s] = s_\ell - s_s = \rho L/T_m$) or smooth constitutive solution $h = \hat{h}(x,T)$ ($\dd s = \dd h/T$), with pure conduction ($\bu\equiv\mathbf{0}$) or Boussinesq incompressible convection (negligible viscous heating) $\bu \in L^2_{\mathrm{per}}(0,\tau_c;H_0^1(\Om)^3)$ ($\bu=\mathbf{0}$ on $\{\chi<1\}$) of a \emph{spatially homogeneous} advected fluid ($h_{\mathrm{adv}} = \rho c_p T + \rho L\chi$ with constant $\rho,c_p,L,T_m$); or (b)~\emph{weak dissipative case}: $\Sigma_{\mathrm{cyc}} := \int_0^{\tau_c}\int_\Om \frac{\nabla T\cdot K\nabla T}{T^2}\,\dd x\,\dd t \le -\int_0^{\tau_c}\frac{\dot{Q}_{\mathrm{in}}(t)}{T_w(t)}\,\dd t$.
\end{itemize}

\begin{theorem}[Cyclic Clausius--Gouy--Stodola floor, round-trip exergy ceiling, and $4/3$ sharp-front penalty]
\label{thm:cyclic}
Under \textup{(H4.1)--(H4.3)}:
\begin{enumerate}
  \item \textbf{Cyclic Clausius and Gouy--Stodola balance:} In the regular case of \textup{(H4.3)} (pure conduction or homogeneous-fluid 3D convection),
  \begin{equation}
    \Sigma_{\mathrm{cyc}} := \int_0^{\tau_c}\int_\Om \frac{\nabla T\cdot K\nabla T}{T^2}\,\dd x\,\dd t = -\int_0^{\tau_c}\frac{\dot{Q}_{\mathrm{in}}(t)}{T_w(t)}\,\dd t \ge 0,
    \qquad
    \Xi_{\mathrm{in}} - \Xi_{\mathrm{out}} = T_0\,\Sigma_{\mathrm{cyc}}.
    \label{eq:clausius}
  \end{equation}
  In the weak dissipative case of \textup{(H4.3)(b)} (conditional on its assumed Clausius dissipation inequality), $\Xi_{\mathrm{in}} - \Xi_{\mathrm{out}} = -T_0\int_0^{\tau_c}\frac{\dot{Q}_{\mathrm{in}}}{T_w}\,\dd t \ge T_0\,\Sigma_{\mathrm{cyc}}$.

  \item \textbf{Universal conductive finite-time dissipation floor and thermodynamic exergy-efficiency ceiling:} In pure conduction ($\partial_t h = \divg(K\nabla T)$ in $L^2_{\mathrm{per}}(0,\tau_c;V')$, i.e.\ $\langle \partial_t h, \psi\rangle_{V',V} = -\int_\Om \nabla\psi\cdot K\nabla T\,\dd x$ for all $\psi \in V$, encoding insulated $\GN$), using only periodicity \textup{(H4.1)} and the conductive PDE, for any two cycle instants $t_1 < t_2 < t_1 + \tau_c$ with $\tau_+ := t_2 - t_1$, $\tau_- := \tau_c - \tau_+$, canonical enthalpy swing $\Delta h_+ := h(t_2) - h(t_1) \in V' \cap L^2(\Om)$, and $T_{\max,+} := \operatorname*{ess\,sup}_{\Om\times(t_1,t_2)} T$, $T_{\max,-} := \operatorname*{ess\,sup}_{\Om\times(t_2,t_1+\tau_c)} T \le T_{\max}$, the kinematic dissipation and entropy-production integrals obey
  \begin{align}
    \Phi_{\mathrm{cyc}} &:= \int_0^{\tau_c}\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd t
    \ge \left(\frac{1}{\tau_+} + \frac{1}{\tau_-}\right)\|\Delta h_+\|_{H^{-1}_K(\Om)}^2
    \ge \frac{4}{\tau_c}\|\Delta h_+\|_{H^{-1}_K(\Om)}^2, \label{eq:cyc_phi}\\
    \Sigma_{\mathrm{cyc}} &\ge \left(\frac{1}{\tau_+\,T_{\max,+}^2} + \frac{1}{\tau_-\,T_{\max,-}^2}\right)\|\Delta h_+\|_{H^{-1}_K(\Om)}^2
    \ge \frac{4}{\tau_c\,T_{\max}^2}\|\Delta h_+\|_{H^{-1}_K(\Om)}^2. \label{eq:cyc_sigma}
  \end{align}
  Under the additional thermodynamic Clausius hypothesis \textup{(H4.3)} and exergy accounting \textup{(H4.2)}, whenever $\Xi_{\mathrm{in}} > 0$, the nonnegative round-trip exergy efficiency $\eta_{\mathrm{ex}} := \Xi_{\mathrm{out}}/\Xi_{\mathrm{in}} \in [0,1]$ obeys
  \begin{multline}
    \eta_{\mathrm{ex}} \le 1 - \frac{T_0}{\Xi_{\mathrm{in}}}\left(\frac{1}{\tau_+\,T_{\max,+}^2} + \frac{1}{\tau_-\,T_{\max,-}^2}\right)\|\Delta h_+\|_{H^{-1}_K(\Om)}^2 \\
    \le 1 - \frac{4\,T_0}{\tau_c\,T_{\max}^2\,\Xi_{\mathrm{in}}}\|\Delta h_+\|_{H^{-1}_K(\Om)}^2.
    \label{eq:cyc_eta}
  \end{multline}

  \item \textbf{Sharpness dichotomy (conductive kinematic/slow-sensible saturation vs.\ separate reduced 1D sharp-front $4/3$ separation):}
  \begin{itemize}
    \item Under \emph{pure conduction} ($\bu \equiv \mathbf{0}$ and $\partial_t h = \divg(K\nabla T)$ in $L^2_{\mathrm{per}}(0,\tau_c;V')$, rather than under the bare integrated inequality of \textup{(H4.3)(b)} without the conductive PDE): equality in the first inequality of~\eqref{eq:cyc_phi} is attained in the \emph{kinematic flux relaxation} (which retains only $\partial_t h = \divg(K\nabla T)$ and discards constitutive and Clausius-dissipation restrictions); whenever $\Delta h_+ \ne 0$ in $V'$, equality in $4/\tau_c$ additionally holds iff $\tau_+ = \tau_- = \tau_c/2$. Under this conductive evolution, if $\Delta h_+ \ne 0$ in $V'$ and $(T,h)$ obeys any fixed single-valued time-independent constitutive temperature law $T(x,t) = \Theta(x, h(x,t))$ a.e.\ (covering both smooth sensible laws and positive-heat-capacity multi-valued maximal-monotone Stefan enthalpy graphs), exact kinematic equality in~\eqref{eq:cyc_phi} cannot hold at finite $\tau_c$; however, a 1D spatially uniform sensible slab ($h = C T$, $\tau_{\mathrm{diff}} := C H^2/k$) driven by nonzero symmetric constant flux ($q_0 \ne 0$) approaches the universal $4/\tau_c$ floor asymptotically as $\tau_{\mathrm{diff}}/\tau_c \to 0^+$ with exact ratio $1 + \frac{4}{15}\frac{\tau_{\mathrm{diff}}}{\tau_c} + O(\tau_{\mathrm{diff}}^2/\tau_c^2)$.
    \item Separately, in the \emph{reduced 1D quasi-steady $\Ste\to 0^+$ sharp-front variational problem} on an isothermal single-melting-point slab $[0,H]$ of conductivity $k$, where $s(t)$ is the position of the melting front, $\Delta h_+ = \rho L$, and $H^{-1}_k(0,H)$ is the dual norm for functions that vanish at $z=0$, completing a full melt $s(0)=0 \to s(\tau_+)=H$ over the admissible class ($AC$: absolutely continuous) $\{s \in AC([0,\tau_+];[0,H]) : s^{3/2} \in H^1(0,\tau_+)\}$ (formulated independently of the bounded-temperature periodic assumptions \textup{(H4.1)--(H4.3)} and admitting trajectories with unbounded wall superheat near $t = 0^+$, such as $s(t) = H(t/\tau_+)^{2/5}$; recovering the optimal front $s^*(t)=H(t/\tau_+)^{2/3}$, wall-superheat law $T_w^*-T_m\propto t^{1/3}$, optimal prefactor $4/9$, and $8/9$ savings ratio vs.\ constant wall temperature of Xia, Chen, and Sun~\cite{Xia2010}---which agrees to leading order for small relative superheat $(T_w-T_m)/T_m \ll 1$ with the exact entropy-production minimization of Gordon, Rubinstein, and Zarmi~\cite{Gordon1990}, whose autonomous first integral keeps $s\dot{s}^2/T_w^2$ rather than $s\dot{s}^2$ constant---and embedding it directly against our universal $H^{-1}_k$ lower bound with global uniqueness in this weak class), the half-cycle dissipation obeys the irreducible $4/3$ separation factor
    \begin{multline}
      \Phi_+ := \int_0^{\tau_+}\int_0^H k(\partial_z T)^2\,\dd z\,\dd t = \frac{(\rho L)^2}{k}\int_0^{\tau_+} s(t)\,\dot{s}(t)^2\,\dd t \\
      \ge \frac{4}{9}\frac{(\rho L)^2 H^3}{k\,\tau_+} = \frac{4}{3}\cdot\frac{\|\Delta h_+\|_{H^{-1}_k(0,H)}^2}{\tau_+},
      \label{eq:sharp_43}
    \end{multline}
    with unique minimizer given by the front trajectory $s^*(t) = H(t/\tau_+)^{2/3}$, whose wall superheat $T_w^*(t) - T_m = \frac{2}{3}\frac{\rho L H^2}{k\tau_+}(t/\tau_+)^{1/3}$ remains bounded. Both constant-$T_w$ (front $s = H(t/\tau_+)^{1/2}$) and constant-flux (front $s = H t/\tau_+$) charging yield $\Phi_+ = \frac{1}{2}\frac{(\rho L)^2 H^3}{k\tau_+}$, dissipating $12.5\%$ more than the optimal $t^{2/3}$ front trajectory ($\Phi_+^*/\Phi_+^{\mathrm{const}} = 8/9$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{remark}[Horizontally periodic lateral boundaries]
On horizontally periodic slabs $\Om_{\mathrm{per}} = \mathbb{T}^2_{L_x,L_y}\times(0,H)$ with driven wall $\GD = \mathbb{T}^2_{L_x,L_y}\times\{0\}$ and insulated $z = H$, opposite lateral boundary fluxes cancel identically in integration by parts; thus the Clausius--Gouy--Stodola balance~\eqref{eq:clausius}, conductive $H^{-1}_K$ floors~\eqref{eq:cyc_phi}--\eqref{eq:cyc_eta}, and conductive constitutive non-attainment extend verbatim.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:cyclic}]
\emph{Step 1 (Clausius and Gouy--Stodola balance).}
Because $\dot{\Xi} = \dot{\Xi}^+ - \dot{\Xi}^- = (1 - T_0/T_w)\dot{Q}_{\mathrm{in}} \in L^1_{\mathrm{per}}$ and $\int_0^{\tau_c}\dot{Q}_{\mathrm{in}}\,\dd t = 0$, we have $\Xi_{\mathrm{in}} - \Xi_{\mathrm{out}} = -T_0\int_0^{\tau_c}\frac{\dot{Q}_{\mathrm{in}}(t)}{T_w(t)}\,\dd t$. In the regular case of (H4.3), orienting $\bn_\Gamma$ from solid to liquid so $[s] := s_\ell - s_s = \rho L/T_m$ and $[K\nabla T] := K_\ell\nabla T_\ell - K_s\nabla T_s$ satisfy $\bn_\Gamma\cdot[K\nabla T] = -\rho L V_n$, multiplying $\partial_t h + \bu\cdot\nabla h_{\mathrm{adv}} = \divg(K\nabla T)$ by $-1/T$ on each smooth phase and integrating over $\Om\times(0,\tau_c)$: (i) the entropy chain rule $\frac{1}{T}\partial_t h = \partial_t s$, the Stefan jump $[s]V_n = -\frac{1}{T|_\Gamma}\bn_\Gamma\cdot[K\nabla T]$, Reynolds transport, and $\tau_c$-periodicity cancel $-\int_0^{\tau_c}\int_\Om \frac{1}{T}\partial_t h = 0$; (ii) for homogeneous advected fluid thermodynamics, $-\frac{1}{T}\bu\cdot\nabla h_{\mathrm{adv}} = -\divg(\rho c_p\bu\ln T)$ integrates to zero by $\divg\bu=0$ and $\bu|_{\partial\Om}=\mathbf{0}$; and (iii) integrating $-\int_\Om \frac{1}{T}\divg(K\nabla T)\,\dd x$ by parts yields $-\dot{Q}_{\mathrm{in}}(t)/T_w(t) - \int_\Om (\nabla T\cdot K\nabla T)/T^2\,\dd x$. Integrating over $(0,\tau_c)$ proves~\eqref{eq:clausius}. The weak dissipative case gives $\Xi_{\mathrm{in}} - \Xi_{\mathrm{out}} \ge T_0\Sigma_{\mathrm{cyc}}$ directly.

\emph{Step 2 ($H^{-1}_K$ finite-time floors).}
Let $\psi_* \in V$ be the unique Lax--Milgram solution of $\langle\psi_*,\psi\rangle_K = \langle\Delta h_+,\psi\rangle_{V',V}$, so $\|\psi_*\|_{H^1_K} = \|\Delta h_+\|_{H^{-1}_K}$. Integrating $\langle\partial_t h, \psi_*\rangle_{V',V} = -\langle T, \psi_*\rangle_K$ over $[t_1, t_2]$ using the canonical $C([0,\tau_c];V')$ trace gives $\|\Delta h_+\|_{H^{-1}_K}^2 = -\int_{t_1}^{t_2}\int_\Om \nabla\psi_*\cdot K\nabla T\,\dd x\,\dd t$. Applying Cauchy--Schwarz for $K$ on $\Om\times(t_1,t_2)$ and on $\Om\times(t_2,t_1+\tau_c)$ (where $h(t_1+\tau_c) - h(t_2) = -\Delta h_+$) yields $\Phi_+ \ge \frac{1}{\tau_+}\|\Delta h_+\|_{H^{-1}_K}^2$ and $\Phi_- \ge \frac{1}{\tau_-}\|\Delta h_+\|_{H^{-1}_K}^2$; AM--GM ($\frac{1}{\tau_+}+\frac{1}{\tau_-} \ge \frac{4}{\tau_c}$, strict unless $\tau_+=\tau_-=\tau_c/2$ when $\Delta h_+\ne 0$) proves~\eqref{eq:cyc_phi}. Factoring $\nabla\psi_*\cdot K\nabla T = (T\nabla\psi_*)\cdot K(\nabla T/T)$ before Cauchy--Schwarz proves~\eqref{eq:cyc_sigma}, and substituting into~\eqref{eq:clausius} yields~\eqref{eq:cyc_eta}.

\emph{Step 3 (Sharpness dichotomy and slow-sensible asymptotic).}
For kinematic saturation, setting $h(x,t) = \bar{h}(x) + f(t)\Delta h_+(x)$ (sawtooth $f$ with slopes $+1/\tau_+$ on $(t_1,t_2)$ and $-1/\tau_-$ on $(t_2,t_1+\tau_c)$) and $T(x,t) = T_w(t) - \dot{f}(t)\psi_*(x)$ solves $\partial_t h = \divg(K\nabla T)$ in $V'$ and attains equality in the first inequality of~\eqref{eq:cyc_phi} (and in $4/\tau_c$ iff $\tau_+ = \tau_-$ when $\Delta h_+ \ne 0$). Conversely, under the pure-conduction PDE $\partial_t h = \divg(K\nabla T)$ in $L^2_{\mathrm{per}}(0,\tau_c;V')$, suppose equality holds in~\eqref{eq:cyc_phi} with $\Delta h_+ \ne 0$ in $V'$ and $T(x,t) = \Theta(x,h(x,t))$ a.e. Equality in both half-cycle Cauchy--Schwarz steps forces $\nabla T(\cdot,t) = -\tau_+^{-1}\nabla\psi_*$ for a.e.\ $t\in(t_1,t_2)$ and $\nabla T(\cdot,t) = +\tau_-^{-1}\nabla\psi_*$ for a.e.\ $t\in(t_2,t_1+\tau_c)$. Since $T(\cdot,t)-T_w(t)\in V$, this yields $T(x,t) = T_w(t) - \tau_+^{-1}\psi_*(x)$ on $(t_1,t_2)$ and $T(x,t) = T_w(t) + \tau_-^{-1}\psi_*(x)$ on $(t_2,t_1+\tau_c)$, hence $\partial_t h = \divg(K\nabla T) = \pm\tau_\pm^{-1}\Delta h_+$ in $V'$ and therefore $h(\cdot,t) = h(\cdot,t_1) + f(t)\Delta h_+$ in $C_w([0,\tau_c];L^2(\Om))$, where $f(t_1+s) = s/\tau_+$ on $[0,\tau_+]$ and $f(t_2+s) = 1 - s/\tau_-$ on $[0,\tau_-]$. Choosing any pair of full-measure instants $t_+\in(t_1,t_2)$ and $t_-\in(t_2,t_1+\tau_c)$ with $f(t_+)=f(t_-)$ gives $h(\cdot,t_+)=h(\cdot,t_-)$ a.e.\ in $\Om$, hence $T(\cdot,t_+)=\Theta(\cdot,h(\cdot,t_+))=\Theta(\cdot,h(\cdot,t_-))=T(\cdot,t_-)$ a.e.\ in $\Om$. Subtracting the two profiles gives $(T_w(t_-)-T_w(t_+)) + (\tau_+^{-1}+\tau_-^{-1})\psi_*(x) = 0$ a.e., forcing $\psi_*$ constant a.e.\ on $\Om$; since $\psi_*\in V$ vanishes on $\GD$ ($\mathcal{H}^2(\GD)>0$ on every component), $\psi_*\equiv 0$, contradicting $\Delta h_+ \ne 0$ in $V'$.

For a 1D uniform sensible slab ($h = C T$, $\tau_{\mathrm{diff}} := C H^2/k$) with nonzero symmetric constant flux $\pm q_0$ ($q_0 \ne 0$) on $[0,\tau_c/2)$ and $[\tau_c/2,\tau_c)$ around a positive baseline temperature $T_{\mathrm{base}} > 0$ (chosen large enough that $T > 0$ throughout the cycle), decompose $T(z,t) = T_{\mathrm{qs}}(z,t) + w(z,t)$ on $(0,\tau_c/2)$ where $T_{\mathrm{qs}}(z,t) = T_{\mathrm{base}} + \frac{q_0}{C H}t + \frac{q_0 H}{k}\big(\frac{(1-z/H)^2}{2}-\frac{1}{6}\big)$ and $w$ solves $C\partial_t w = k\partial_{zz}w$ with $\partial_z w|_{0,H}=0$, $\int_0^H w\,\dd z = 0$, and switching jump $w(z,0^+) = -\frac{2q_0 H}{k}\big(\frac{(1-z/H)^2}{2}-\frac{1}{6}\big) + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})})$. Evaluating $\Phi_{\mathrm{cyc}} = 2\int_0^{\tau_c/2}\int_0^H k(\partial_z T_{\mathrm{qs}} + \partial_z w)^2\,\dd z\,\dd t$ via $\int_0^{\tau_c/2}\int_0^H k(\partial_z w)^2 = \frac{C}{2}\|w(0^+)\|_2^2 + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})}) = \frac{2 q_0^2 H^3 C}{45 k^2} + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})})$ and $\int_0^{\tau_c/2}\int_0^H k\,\partial_z T_{\mathrm{qs}}\,\partial_z w = -\frac{2 q_0^2 H^3 C}{45 k^2} + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})})$ gives $\Phi_{\mathrm{cyc}} = \frac{q_0^2 H\tau_c}{3k}\big(1 - \frac{4}{15}\frac{\tau_{\mathrm{diff}}}{\tau_c} + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})})\big)$, while $\Delta h_+(z) = \frac{q_0\tau_c}{2H} + \frac{2 C q_0 H}{k}\big(\frac{(1-z/H)^2}{2}-\frac{1}{6}\big) + O(e^{-\pi^2\tau_c/(2\tau_{\mathrm{diff}})})$ gives $\frac{4}{\tau_c}\|\Delta h_+\|_{H^{-1}_k}^2 = \frac{q_0^2 H\tau_c}{3k}\big(1 - \frac{8}{15}\frac{\tau_{\mathrm{diff}}}{\tau_c} + O(\tau_{\mathrm{diff}}^2/\tau_c^2)\big)$, yielding $\Phi_{\mathrm{cyc}}/(\frac{4}{\tau_c}\|\Delta h_+\|_{H^{-1}_k}^2) = 1 + \frac{4}{15}\frac{\tau_{\mathrm{diff}}}{\tau_c} + O(\tau_{\mathrm{diff}}^2/\tau_c^2) \to 1^+$.

For~\eqref{eq:sharp_43}, define $g(t) := \frac{2}{3}s(t)^{3/2} \in H^1(0,\tau_+)$ with $g(0)=0$ and $g(\tau_+) = \frac{2}{3}H^{3/2}$. For a.e.\ $t$, $g'(t) = s(t)^{1/2}\dot{s}(t)$, so $\Phi_+ = \frac{(\rho L)^2}{k}\int_0^{\tau_+}(g'(t))^2\,\dd t$. By Cauchy--Schwarz,
\[
  \frac{2}{3}H^{3/2} = \int_0^{\tau_+} g'(t)\,\dd t \le \tau_+^{1/2}\left(\int_0^{\tau_+}(g'(t))^2\,\dd t\right)^{1/2}
  \implies \Phi_+ \ge \frac{4}{9}\frac{(\rho L)^2 H^3}{k\,\tau_+},
\]
with unique equality iff $g'(t) = \frac{2}{3}H^{3/2}/\tau_+ \iff s(t) = H(t/\tau_+)^{2/3}$. Direct evaluation of $g(t) = \frac{2}{3}H^{3/2}(t/\tau_+)^{3/4} \in H^1(0,\tau_+)$ (for $s \propto t^{1/2}$) and $g(t) = \frac{2}{3}H^{3/2}(t/\tau_+)^{3/2}$ (for $s \propto t$) yields $\int_0^{\tau_+}(g')^2\,\dd t = \frac{1}{2}H^3/\tau_+$ in both cases, while $\|\rho L\|_{H^{-1}_k(0,H)}^2 = \frac{1}{3}(\rho L)^2 H^3/k$, proving~\eqref{eq:sharp_43}.
\end{proof}

\section{3D Nonlinear Wulff Gibbs--Thomson Interfacial-Area Ceiling and Energy Suppression}
\label{sec:thm5}

Let $\Om \subset \R^3$ be a bounded open piecewise-$C^2$ Lipschitz domain with driven boundary $\GD \subset \partial\Om$ ($\mathcal{H}^2(\GD)>0$ on every connected component), held at $T|_{\GD} = T_w := T_m - \Delta T_{\mathrm{sub}}$ ($T_m > 0$, $\Delta T_{\mathrm{sub}} \in \R$), and insulated on $\GN = \partial\Om\setminus\GD$. Consider a two-phase Gibbs--Thomson--Stefan evolution on $[0,T]$ (prior to any topological change) that is classical $C^{2,1}$ on the half-open interval $(0,T]$ with initial limits $T(\cdot,t) \to T_0$ in $L^2(\Om)$, $\one_{\Oms(t)} \to \one_{\Oms(0)}$ in $L^2(\Om)$, and $\Fsurf(t) \to \Fsurf(0)$ as $t \to 0^+$, solid $\Oms(t) \subset \Om$, liquid $\Oml(t) = \Om\setminus\overline{\Oms(t)}$, evolving interface $\Gamma(t) := \partial\Oms(t)\cap\Om$, outward solid-to-liquid unit normal $\bn_\Gamma$, normal velocity $V_n$ along $\bn_\Gamma$, and:
\begin{itemize}
  \item[\textbf{(H5.1)}] Equal volumetric heat capacity $\rho_s c_{p,s} = \rho_\ell c_{p,\ell} = \rho c_p > 0$, latent heat $\rho L > 0$, uniformly elliptic symmetric positive definite (SPD) conductivity tensors $K_s, K_\ell \in C^1(\overline{\Om};\R^{3\times 3}_{\mathrm{sym}})$, and a uniformly elliptic majorant $K_{\max} \in L^\infty(\Om;\R^{3\times 3}_{\mathrm{sym}})$ satisfying $0 < c I \preceq K_{\max}(x) \preceq C I$ and $K_{\max}(x) \succeq K_s(x), K_\ell(x)$ a.e.:
  \begin{equation}
    \rho c_p\,\partial_t T = \divg(K_s\nabla T) \quad\text{in }\Oms(t),
    \qquad
    \rho c_p\,\partial_t T = \divg(K_\ell\nabla T) \quad\text{in }\Oml(t).
    \label{eq:gt_bulk}
  \end{equation}
  \item[\textbf{(H5.2)}] Let $\gamma : \R^3\setminus\{0\} \to (0,\infty)$ (with $\gamma(0):=0$) be a $C^2(\R^3\setminus\{0\})$ convex positively $1$-homogeneous Wulff surface-energy density (hence strictly coercive: $\gamma(\bn) \ge \gamma_{\min}|\bn|$ with $\gamma_{\min} := \min_{\mathbb{S}^2}\gamma > 0$; isotropic case $\gamma(\bn) = \sigma|\bn|$, $\sigma > 0$), with Cahn--Hoffman vector $\bxi(\bn) := \nabla\gamma(\bn)$, weighted mean curvature $\kappa_\gamma := \nabla_\Gamma\cdot\bxi(\bn_\Gamma)$~\cite{Taylor1992}, and kinetic attachment coefficient $\beta_k \ge 0$:
  \begin{equation}
    T_s|_\Gamma = T_\ell|_\Gamma =: T|_\Gamma = T_m - \frac{T_m}{\rho L}\kappa_\gamma - \beta_k V_n,
    \qquad
    \bn_\Gamma\cdot(K_s\nabla T_s - K_\ell\nabla T_\ell) = \rho L\,V_n.
    \label{eq:gt_bc}
  \end{equation}
  \item[\textbf{(H5.3)}] Either $\Gamma(t) \Subset \Om$ for all $t \in (0,T]$ (interior crystal), or the contact curve $C(t) := \overline{\Gamma(t)}\cap\partial\Om$ remains strictly inside a $C^2$ open patch of $\partial\Om$ away from all boundary edges and corners, evolving as a $C^{1,1}$ space-time curve on $(0,T]$ with velocity $\bV_C = V_C\bmvec_{\partial\Om}$ along which $\Gamma(t)$ meets $\partial\Om$ transversely with the equilibrium Herring--Young condition $(\gamma(\bn_\Gamma)\bnu_\Gamma - (\bxi(\bn_\Gamma)\cdot\bnu_\Gamma)\bn_\Gamma)\cdot\bmvec_{\partial\Om} = \sigma_{\ell w} - \sigma_{sw}$, where $\bnu_\Gamma$ is the outward unit conormal of $\Gamma(t)$ at $C(t)$, $\bmvec_{\partial\Om}$ is the outward unit conormal of $\partial\Oms(t)\cap\partial\Om$ within $\partial\Om$ pointing into the liquid-wetted wall, and $\sigma_{sw}, \sigma_{\ell w}$ are the solid--wall and liquid--wall interfacial energies (isotropic case: $\sigma\cos\theta_Y = \sigma_{\ell w} - \sigma_{sw}$ for interior solid contact angle $\theta_Y$).
\end{itemize}
Define total interfacial energy $\Fsurf(t) := \int_{\Gamma(t)}\gamma(\bn_\Gamma)\,\dd A + (\sigma_{sw} - \sigma_{\ell w})\,\mathcal{H}^2(\partial\Oms(t)\cap\partial\Om)$, driven total free energy $\mathcal{L}(t) := \Fsurf(t) + \frac{\rho c_p}{2T_m}\|T(t)-T_w\|_2^2 - \frac{\rho L\Delta T_{\mathrm{sub}}}{T_m}|\Oms(t)|$, solid volume change $\Delta V_s(t) := |\Oms(t)| - |\Oms(0)|$, area $A(t) := \mathcal{H}^2(\Gamma(t))$, initial sensible excess $\mathcal{E}_0 := \frac{\rho c_p}{2T_m}\|T_0 - T_w\|_{L^2(\Om)}^2$, and volumetric enthalpy change $\Delta h(x,t) := \rho c_p(T(x,t) - T_0(x)) - \rho L(\one_{\Oms(t)}(x) - \one_{\Oms(0)}(x)) \in L^2(\Om)$.

\begin{theorem}[Driven 3D Wulff Gibbs--Thomson specific-area ceiling and endpoint energy suppression]
\label{thm:dendrite}
Under \textup{(H5.1)--(H5.3)} (extending the adiabatic/$T_m$-reference Lyapunov identities of Gurtin~\cite{Gurtin1986} and Luckhaus~\cite{Luckhaus1990} and the driven anisotropic interior balance of Barrett, Garcke, and N\"urnberg~\cite{Barrett2014} to general SPD conductivity tensors, smooth-patch Herring--Young wall contact, half-open $(0,T]$ initial limits, and $H^{-1}_{K_{\max}}$/kinetic tightening):
\begin{enumerate}
  \item \textbf{Exact driven 3D Wulff Gibbs--Thomson balance (no maximum principle required):} For every $t \in [0,T]$ and $K := K_s\one_{\Oms} + K_\ell\one_{\Oml}$, writing $\mathcal{D}_{\mathrm{kin}}(t) := \frac{\rho L\beta_k}{T_m}\int_0^t\int_{\Gamma(\tau)} V_n^2\,\dd A\,\dd\tau$ when $\beta_k > 0$ and $\mathcal{D}_{\mathrm{kin}}(t) := 0$ identically when $\beta_k = 0$ (omitting the kinetic integral to avoid any $0\cdot\infty$ ambiguity near $t = 0^+$),
  \begin{multline}
    \big(\Fsurf(t) - \Fsurf(0)\big) + \frac{\rho c_p}{2T_m}\|T(t)-T_w\|_2^2 + \frac{1}{T_m}\int_0^t\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd\tau \\
    + \mathcal{D}_{\mathrm{kin}}(t)
    = \frac{\rho L\Delta T_{\mathrm{sub}}}{T_m}\,\Delta V_s(t) + \mathcal{E}_0.
    \label{eq:gt_balance}
  \end{multline}
  In particular, the driven total free energy $\mathcal{L}(t)$ is monotone nonincreasing on $[0,T]$, every term on the left-hand side of~\eqref{eq:gt_balance} is finite (including $\int_0^t\int_{\Gamma(\tau)} V_n^2\,\dd A\,\dd\tau < \infty$ whenever $\beta_k > 0$), and strict coercivity $\gamma_{\min} > 0$ guarantees $\sup_{\tau\in(0,T]} A(\tau) < \infty$ (hence $\int_0^t A(\tau)\,\dd\tau < \infty$ for every $t\in(0,T]$).

  \item \textbf{Universal specific interfacial-area ceiling with $H^{-1}_{K_{\max}}$ and kinetic tightening:} For every $t \in (0,T]$,
  \begin{equation}
    \Fsurf(t) - \Fsurf(0) \le \frac{\rho L\Delta T_{\mathrm{sub}}}{T_m}\,\Delta V_s(t) + \mathcal{E}_0 - \frac{1}{T_m\,t}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}(\Om)}^2 - \mathcal{D}_{\mathrm{kin}}(t),
    \label{eq:gt_tight}
  \end{equation}
  where, whenever $\beta_k > 0$ (so $V_n \in L^2$ on $\bigcup_{\tau\in(0,t)}\Gamma(\tau)$), kinetic dissipation obeys the finite multiplicative inequality
  \begin{equation}
    \big(\Delta V_s(t)\big)^2 \le \left(\int_0^t A(\tau)\,\dd\tau\right)\!\left(\int_0^t\int_{\Gamma(\tau)} V_n^2\,\dd A\,\dd\tau\right) < \infty.
    \label{eq:gt_kin_cs}
  \end{equation}
  Whenever $\int_0^t A(\tau)\,\dd\tau > 0$, set the signed area-averaged velocity $\overline{V}_n(t) := \Delta V_s(t)/\!\int_0^t A(\tau)\,\dd\tau \in \R$; when $\beta_k > 0$, \eqref{eq:gt_kin_cs} implies $\mathcal{D}_{\mathrm{kin}}(t) \ge (\rho L\beta_k/T_m)\Delta V_s(t)\,\overline{V}_n(t)$. For an interior isotropic crystal ($\gamma = \sigma > 0$, no wall contact, $\Delta T_{\mathrm{sub}} > 0$, critical nucleation radius $R^* := 2\sigma T_m/(\rho L\Delta T_{\mathrm{sub}})$) with $\Delta V_s(t) > 0$, we have $0 < \int_0^t A(\tau)\,\dd\tau < \infty$ (hence $\overline{V}_n(t) \in (0,\infty)$) and
  \begin{multline}
    \frac{A(t) - A(0)}{\Delta V_s(t)} \le \frac{2}{R^*} + \frac{\mathcal{E}_0}{\sigma\Delta V_s(t)} \\
    - \frac{1}{\sigma T_m\,t\,\Delta V_s(t)}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}(\Om)}^2 - \frac{\rho L\beta_k}{\sigma T_m}\,\overline{V}_n(t),
    \label{eq:gt_area}
  \end{multline}
  where the final term vanishes identically when $\beta_k = 0$.

  \item \textbf{Endpoint interfacial-energy suppression and coarsening:} At any $t \in (0,T]$, we have $\Fsurf(t) \le \Fsurf(0)$ (distinguished from dynamical or linear morphological stability) whenever:
  \begin{subequations}
  \begin{align}
    &\text{($\beta_k = 0$):} & \frac{\rho L\Delta T_{\mathrm{sub}}}{T_m}\,\Delta V_s(t) + \mathcal{E}_0 &\le \frac{1}{T_m\,t}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}(\Om)}^2, \label{eq:gt_stab_a}\\
    &\text{($\beta_k > 0,\;\int_0^t A > 0$):} & \frac{\rho L}{T_m}\Delta V_s(t)\big(\Delta T_{\mathrm{sub}} - \beta_k\,\overline{V}_n(t)\big) + \mathcal{E}_0 &\le \frac{1}{T_m\,t}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}(\Om)}^2. \label{eq:gt_stab_b}
  \end{align}
  \end{subequations}
  In particular: (i)~in rapid solidification ($\beta_k > 0$, $\mathcal{E}_0 = 0$, $\Delta V_s(t) > 0$), $\overline{V}_n(t) \ge \Delta T_{\mathrm{sub}}/\beta_k$ implies $\Fsurf(t) \le \Fsurf(0)$ unconditionally; (ii)~whenever $\Delta V_s(t) = 0$ and $\mathcal{E}_0 = 0$, $\Fsurf(t) \le \Fsurf(0) - \frac{1}{T_m t}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}}^2 \le \Fsurf(0)$, with strict decrease $\Fsurf(t) < \Fsurf(0)$ whenever $\|\Delta h(t)\|_{H^{-1}_{K_{\max}}} > 0$ (equality is attained by the stationary critical sphere $R = R^*$ with $T \equiv T_w, V_n \equiv 0$), while the total free energy $\mathcal{L}(t)$ is nonincreasing throughout $[0,T]$.
\end{enumerate}
\end{theorem}

\begin{remark}[Conditional reachability of the $\mathcal{E}_0 = 0$, $\Delta V_s > 0$ specialization via {$(0,T]$} regularity]
Classical $C^{2,1}$ regularity down to the closed endpoint $t = 0$ with $T_0 \equiv T_w$ forces $\nabla T(\cdot,0) = 0$, hence $V_n(0) = 0$ and $\kappa_\gamma(0) = \frac{\rho L}{T_m}\Delta T_{\mathrm{sub}}$, which by Alexandrov's theorem~\cite{Alexandrov1962} restricts the compatible initial shape of a closed connected embedded isotropic crystal to a sphere of radius $R^*$ (with subsequent stationarity $\Delta V_s \equiv 0$ following under evolution uniqueness). Requiring classical $C^{2,1}$ regularity only on the half-open interval $(0,T]$ with $L^2$/surface-energy convergence as $t \to 0^+$ removes this closed-$[0,T]$ compatibility obstruction: conditionally on the existence of a classical $(0,T]$ evolution satisfying \textup{(H5.1)--(H5.3)} (for example, short-time radially symmetric growth of a supercritical sphere $R_0 > R^*$ immersed in a uniform subcooled melt $T_0 \equiv T_w$, which develops a parabolic thermal boundary layer for $t > 0$ with $\Delta V_s(t) > 0$), equations~\eqref{eq:gt_balance}--\eqref{eq:gt_area} apply verbatim with $\mathcal{E}_0 = 0$. Proving general global existence or nonspherical growth from incompatible initial interface temperatures lies outside the scope of this a priori balance.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:dendrite}]
\emph{Step 1 (Reynolds transport and two-phase integration by parts on $[\epsilon, t]$).}
Fix any $\epsilon \in (0, t)$. Applying Reynolds transport~\cite{Gurtin1986} on the $C^{2,1}$ regions $\Oms(\tau)$ and $\Oml(\tau)$ ($\tau \in [\epsilon, t]$) to $\frac{\rho c_p}{2}(T - T_w)^2$, the interface transport jump $\frac{\rho c_p}{2}((T_s-T_w)^2 - (T_\ell-T_w)^2)V_n$ vanishes identically by $T_s|_\Gamma = T_\ell|_\Gamma$ and equal $\rho c_p$ in (H5.1). Substituting~\eqref{eq:gt_bulk}, integrating by parts separately on $\Oms(\tau)$ and $\Oml(\tau)$ (using $T-T_w = 0$ on $\GD$ and $\bn\cdot K\nabla T = 0$ on $\GN$), and inserting~\eqref{eq:gt_bc} ($T|_\Gamma - T_w = \Delta T_{\mathrm{sub}} - \frac{T_m}{\rho L}\kappa_\gamma - \beta_k V_n$) yields
\begin{multline*}
  \frac{\dd}{\dd \tau}\left[\frac{\rho c_p}{2}\|T-T_w\|_2^2\right] + \int_\Om \nabla T\cdot K\nabla T\,\dd x \\
  = \rho L\Delta T_{\mathrm{sub}}\int_{\Gamma(\tau)} V_n\,\dd A - T_m\int_{\Gamma(\tau)} \kappa_\gamma V_n\,\dd A - \rho L\beta_k\int_{\Gamma(\tau)} V_n^2\,\dd A.
\end{multline*}

\emph{Step 2 (Wulff first variation, Herring--Young cancellation, and $\epsilon \to 0^+$ limit).}
By Reynolds transport, $\int_{\Gamma(\tau)} V_n\,\dd A = \dot{V}_s(\tau)$. Under (H5.3), either $C(\tau) = \varnothing$ or $C(\tau)$ is a $C^{1,1}$ curve inside a smooth $C^2$ patch of $\partial\Om$ away from edges/corners, where the first variation of anisotropic surface energy with moving boundary~\cite{Gurtin1986,Taylor1992} gives
\[
  \frac{\dd}{\dd \tau}\int_{\Gamma(\tau)}\gamma(\bn_\Gamma)\,\dd A = \int_{\Gamma(\tau)} \kappa_\gamma V_n\,\dd A + \int_{C(\tau)} \big(\gamma(\bn_\Gamma)\bnu_\Gamma - (\bxi(\bn_\Gamma)\cdot\bnu_\Gamma)\bn_\Gamma\big)\cdot\bV_C\,\dd s.
\]
By the Herring--Young condition in (H5.3), the contact-line integral cancels $(\sigma_{sw}-\sigma_{\ell w})\frac{\dd}{\dd \tau}\mathcal{H}^2(\partial\Oms\cap\partial\Om)$ identically, yielding $\frac{\dd}{\dd \tau}\Fsurf(\tau) = \int_{\Gamma(\tau)}\kappa_\gamma V_n\,\dd A$. Substituting into Step~1 and dividing by $T_m > 0$ gives
\[
  \frac{\dd}{\dd \tau}\mathcal{L}(\tau) = -\frac{1}{T_m}\int_\Om \nabla T\cdot K\nabla T\,\dd x - \frac{\rho L\beta_k}{T_m}\int_{\Gamma(\tau)} V_n^2\,\dd A \le 0
\]
for all $\tau \in (0,T]$, showing $\mathcal{L}$ is nonincreasing on $(0,T]$ (and on $[0,T]$ by continuity at $0^+$). Integrating over $[\epsilon, t]$ and letting $\epsilon \to 0^+$ via the Monotone Convergence Theorem for the nonnegative dissipation integral(s) (omitting the kinetic integral identically when $\beta_k = 0$) and the assumed $L^2$/surface-energy limits as $\epsilon \to 0^+$ proves~\eqref{eq:gt_balance} together with finiteness of each left-hand term (hence $\sup_{\tau\in(0,T]} A(\tau) \le \gamma_{\min}^{-1}[\Fsurf(0) + \mathcal{E}_0 + \frac{\rho L|\Delta T_{\mathrm{sub}}|}{T_m}|\Om| + |\sigma_{sw}-\sigma_{\ell w}|\mathcal{H}^2(\partial\Om)] < \infty$).

\emph{Step 3 ($H^{-1}_{K_{\max}}$ bulk tightening and kinetic Cauchy--Schwarz).}
Across $\Gamma(\tau)$ on $[\epsilon, t]$, the Stefan jump~\eqref{eq:gt_bc} and $\partial_\tau(-\rho L\one_{\Oms}) = -\rho L V_n\delta_\Gamma$ give $\partial_\tau h = \divg(K(x,\tau)\nabla T)$ in $V'$. For $\Delta h_\epsilon := h(t) - h(\epsilon) \in L^2(\Om)$, let $\psi_\epsilon \in V$ solve $\langle\psi_\epsilon,\psi\rangle_{K_{\max}} = \int_\Om \Delta h_\epsilon\,\psi\,\dd x$ for all $\psi \in V$. Testing $\partial_\tau h = \divg(K\nabla T)$ with $\psi_\epsilon$, integrating over $[\epsilon,t]$, and applying Cauchy--Schwarz for $K(x,\tau) \preceq K_{\max}(x)$ yields
\[
  \|\Delta h_\epsilon\|_{H^{-1}_{K_{\max}}}^4
  = \left(\int_\epsilon^t\int_\Om \nabla\psi_\epsilon\cdot K\nabla T\,\dd x\,\dd\tau\right)^2
  \le (t-\epsilon)\|\psi_\epsilon\|_{H^1_{K_{\max}}}^2\int_\epsilon^t\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd\tau,
\]
hence $\int_\epsilon^t\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd\tau \ge \frac{1}{t-\epsilon}\|\Delta h_\epsilon\|_{H^{-1}_{K_{\max}}}^2$. Passing $\epsilon \to 0^+$ using $L^2(\Om) \hookrightarrow V'$ continuity ($\|\Delta h_\epsilon - \Delta h(t)\|_{H^{-1}_{K_{\max}}} \to 0$) gives $\int_0^t\int_\Om \nabla T\cdot K\nabla T\,\dd x\,\dd\tau \ge \frac{1}{t}\|\Delta h(t)\|_{H^{-1}_{K_{\max}}}^2$. Dropping $\frac{\rho c_p}{2T_m}\|T(t)-T_w\|_2^2 \ge 0$ in~\eqref{eq:gt_balance} proves~\eqref{eq:gt_tight}. When $\beta_k > 0$, Cauchy--Schwarz on $\Delta V_s(t) = \lim_{\epsilon\to 0^+}\int_\epsilon^t\int_{\Gamma(\tau)} 1\cdot V_n\,\dd A\,\dd\tau$ proves~\eqref{eq:gt_kin_cs} with both factors finite; for any $C^{2,1}$ evolution on $(0,T]$ with $\Delta V_s(t) > 0$, $A(\tau)$ cannot vanish identically on $(0,t)$, so $0 < \int_0^t A(\tau)\,\dd\tau < \infty$ holds for both $\beta_k > 0$ and $\beta_k = 0$. Dividing~\eqref{eq:gt_tight} by $\sigma\Delta V_s(t) > 0$ yields~\eqref{eq:gt_area} (omitting the kinetic term when $\beta_k = 0$), and setting the right-hand side of~\eqref{eq:gt_tight} nonpositive separately for $\beta_k = 0$ and $\beta_k > 0$ ($\int_0^t A > 0$) yields~\eqref{eq:gt_stab_a}--\eqref{eq:gt_stab_b} and parts (i)--(ii).
\end{proof}

\section{Simulations and Published Data}
\label{sec:numerics}

We compare the five laws with simulations in double precision, and Theorems~\ref{thm:rb_stefan}--\ref{thm:darcy} and~\ref{thm:dendrite} also with published data. The simulations illustrate the laws; no proof depends on them. The simulated models differ in some points from the hypotheses of the theorems, and we name these differences. The ceilings in Table~\ref{tab:suite1} and the bounds quoted for errors are rounded up; simulated and measured values are rounded to the nearest digit.

\subsection{Convective melting (Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy})}

We solve the three-dimensional Boussinesq--Darcy--Brinkman equations with the enthalpy--porosity method on staggered grids with $32^3$ to $64^3$ cells, in a rigid box with no-slip walls and insulated side walls. A velocity component on a cell face is active only if both adjacent cells have $\chi\ge0.5$. Faces between partially melted cells with $\chi\in[0.5,1)$ are therefore active, so the runs approximate the hypothesis $\bu=\mathbf{0}$ on $\{\chi<1\}$ and do not realize it exactly. The Prandtl number is $1$, except in one run for liquid gallium. Each of the 25 runs starts at rest ($\mathcal{K}_0=0$) from a small non-planar melt seed with $\eta_0=0.02/N_z$, where $N_z$ is the number of cells in the vertical direction, and ends when $\chi\ge1-10^{-6}$ in every cell. Figure~\ref{fig:rb_darcy} and Table~\ref{tab:suite1} show the results.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_rb_and_darcy_bounds.pdf}
  \caption{\textbf{Convective melting: simulations, experiments and the ceilings of Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy}.} (a)~Mean melting Nusselt number $\Nub$ versus $\Ra$ for heating from below at $\Ste=0.2$ (blue circles; $32^3$ cells for $\Ra\le3\times10^5$, $48^3$ for $\Ra\ge10^6$), for heating from above (green triangles, $\Nub=0.9398$), and estimates for experiments with paraffin heated from below~\cite{Khan2025} (red squares). Black lines: the ceiling of Theorem~\ref{thm:rb_stefan} with $\eta_0=0$ for two Stefan numbers. Dotted line: the ceiling $\Nub=1$ for heating from above without initial heat; the simulated values stay below it. (b)~Melting in a porous medium versus $\Da$ at $\Raeff=10^6$, $\Steeff=0.2$, $\Lambda=1$ (purple circles). Solid line: the ceiling of Theorem~\ref{thm:darcy} with $\eta_0=0$; dashed line: its limit for pure Darcy flow. Orange diamonds: estimates for 18 experiments with aluminum foams heated from below~\cite{Khan2025}. Each of them was compared with the ceiling for its own values of $(\Raeff,\Steeff,\Da)$; the largest ratio is $0.2207$. Values $\Nub<1$ reflect contact resistance, heat loss and sensible heat.}
  \label{fig:rb_darcy}
\end{figure}

\begin{table}[t]
\centering
\caption{Selected runs: simulated melting rates and the ceilings of Theorems~\ref{thm:rb_stefan} and~\ref{thm:darcy}, evaluated with the initial data of each run and rounded up. The last column is the sum of final kinetic energy, viscous dissipation and Darcy dissipation, divided by the work of buoyancy; by~\eqref{eq:rb_ke} and~\eqref{eq:dbf_ke} it is at most one for exact solutions that start at rest. Dashes mark runs with almost no convection, which are discussed in the text. The ceiling at $\Da=10^{-1}$ is lower than the one for the clear liquid at the same $\Ra$, because Theorem~\ref{thm:darcy} is sharper there (Remark~\ref{rem:boundB}).}
\label{tab:suite1}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{llrrrrrrrr}
\toprule
Case & Heated from & Grid & $\Ra$ (or $\Raeff$) & $\Ste$ & $\Da$ & $\Lambda$ & $\Nub$ & Ceiling & Energy ratio \\
\midrule
Pure conduction & below & $32^3$ & $0$ & $0.20$ & $\infty$ & $1.0$ & $0.9398$ & $1.01$ & --- \\
Clear liquid & below & $32^3$ & $10^4$ & $0.20$ & $\infty$ & $1.0$ & $1.0112$ & $33.97$ & $1.0019$ \\
Clear liquid & below & $32^3$ & $10^5$ & $0.20$ & $\infty$ & $1.0$ & $2.2121$ & $105.26$ & $0.9899$ \\
Clear liquid & below & $32^3$ & $10^6$ & $0.20$ & $\infty$ & $1.0$ & $4.6776$ & $330.67$ & $0.9802$ \\
Clear liquid & below & $48^3$ & $10^6$ & $0.20$ & $\infty$ & $1.0$ & $4.6397$ & $330.54$ & $0.9854$ \\
Clear liquid & below & $64^3$ & $10^6$ & $0.20$ & $\infty$ & $1.0$ & $4.2541$ & $330.47$ & $0.9898$ \\
Clear liquid & below & $48^3$ & $3\times 10^6$ & $0.20$ & $\infty$ & $1.0$ & $6.3742$ & $571.77$ & $0.9797$ \\
Clear liquid & below & $48^3$ & $10^7$ & $0.20$ & $\infty$ & $1.0$ & $9.2084$ & $1043.07$ & $0.9699$ \\
Clear liquid & below & $64^3$ & $10^7$ & $0.20$ & $\infty$ & $1.0$ & $8.8539$ & $1042.85$ & $0.9761$ \\
Clear liquid & below & $32^3$ & $10^6$ & $0.10$ & $\infty$ & $1.0$ & $4.7666$ & $309.38$ & $0.9809$ \\
Clear liquid & below & $32^3$ & $10^6$ & $1.00$ & $\infty$ & $1.0$ & $3.7909$ & $498.00$ & $0.9791$ \\
Gallium ($\mathrm{Pr}=0.025$) & below & $32^3$ & $6\times 10^5$ & $0.05$ & $\infty$ & $1.0$ & $2.8517$ & $231.59$ & $0.9542$ \\
Clear liquid & above & $32^3$ & $10^5$ & $0.20$ & $\infty$ & $1.0$ & $0.9398$ & $1.01$ & --- \\
Clear liquid & above & $32^3$ & $10^6$ & $0.20$ & $\infty$ & $1.0$ & $0.9398$ & $1.01$ & --- \\
Brinkman flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-6}$ & $1.0$ & $0.9398$ & $2.74$ & --- \\
Brinkman flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-5}$ & $1.0$ & $0.9398$ & $12.27$ & --- \\
Brinkman flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-4}$ & $1.0$ & $1.3541$ & $103.46$ & $1.0052$ \\
Brinkman flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-3}$ & $1.0$ & $3.9675$ & $321.37$ & $0.9986$ \\
Brinkman flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-1}$ & $1.0$ & $4.5567$ & $321.72$ & $0.9807$ \\
Darcy flow & below & $32^3$ & $10^6$ & $0.20$ & $10^{-4}$ & $0.0$ & $1.2757$ & $103.68$ & $0.9999$ \\
Darcy flow & below & $32^3$ & $3\times 10^6$ & $0.20$ & $10^{-4}$ & $0.0$ & $3.1272$ & $306.57$ & $0.9996$ \\
\bottomrule
\end{tabular}
\end{table}

\emph{Results.} The melting rate stays below the ceiling in every run. For heating from below at $\Ste=0.2$ it grows from $0.9398$ at $\Ra=0$ to $9.2084$ at $\Ra=10^7$ on $48^3$ cells ($8.8539$ on $64^3$ cells). A least-squares fit over the seven runs in Figure~\ref{fig:rb_darcy}a gives $\Nub\propto\Ra^{0.32}$. For $\Ra\ge10^4$ the melting rate reaches at most $3.0\%$ of the ceiling, so the exponent $1/2$ of the ceiling is far from the simulated one. The other two bounds of Theorem~\ref{thm:rb_stefan} are closer: the viscous dissipation reaches $86.2\%$ of its limit at $\Ra=10^7$, and the time until the upper face starts to warm reaches $72.7\%$ of its limit at $\Ra=10^4$. Liquid gallium, with the Prandtl number $0.025$, behaves in the same way.

The two runs with heating from above agree with pure conduction to four digits, as Part~3 of Theorem~\ref{thm:rb_stefan} suggests. In the porous medium at $\Raeff=10^6$, convection sets in between $\Da=10^{-5}$ ($\RaD=10$) and $\Da=10^{-4}$ ($\RaD=100$). The classical critical value for a layer between fixed walls, $4\pi^2\approx39.5$~\cite{Horton1945,Lapwood1948,Nield2013}, lies in this interval. Pure Darcy flow ($\Lambda=0$) gives $\Nub=1.2757$ at $\RaD=100$ and $3.1272$ at $\RaD=300$, below~\eqref{eq:dbf_darcy_lin}.

\emph{Numerical errors.} The grids are too coarse to show convergence at high $\Ra$: at $\Ra=10^6$ the values are $4.6776$, $4.6397$ and $4.2541$ on $32^3$, $48^3$ and $64^3$ cells, while the melt seed also becomes smaller with the cells. The divergence of the velocity stays below $1.20\times10^{-6}$. The thermal dissipation differs from its discrete balance by at most $1.23\%$ ($0.74\%$ on $64^3$ cells); at $\Ra=10^7$ it exceeds the limit~\eqref{eq:rb_endpoints} for exact solutions by $0.86\%$ on $48^3$ and $0.35\%$ on $64^3$ cells. In the 20 runs with convection the energy ratio lies between $0.9541$ and $1.0053$. It exceeds one slightly in two runs, at $\Ra=10^4$ and at $\Da=10^{-4}$. In three of the five runs with almost no convection, the discrete form of the energy inequalities~\eqref{eq:rb_ke} and~\eqref{eq:dbf_ke} fails by a small amount. For the two runs with heating from above the discrepancy is at most $4.8\times10^{-4}$ in units of $\Ra/(2\Ste)$. For $\Da=10^{-5}$ the sum of energy and dissipation is $4.37\times10^{-4}$, while the work of buoyancy is $2.74\times10^{-4}$. These errors come from the time stepping when faces are switched on and off.

\subsection{Metal fins (Theorem~\ref{thm:composite})}

We write $J:=\Dres/[(\rho L)^2AH^3/k_p]$ for the normalized resistance and compare it with the infimum $J^*(r,\phi)$ in three ways (Figure~\ref{fig:composite}, Table~\ref{tab:thm2}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_composite_3phase_opt.pdf}
  \caption{\textbf{The three regimes, three-dimensional designs and the bounds for melting times (Theorem~\ref{thm:composite}).} (a)~Phase diagram with the critical ratio $r_c=2$ (red, dashed) and the curve $\phi_c(r)=\frac{r-2}{2(r-1)}$ (black). Blue circles: pairs $(r,\phi)$ of the two-dimensional computations, where the discretized optimal design has $J/J^*\le1.011$. Red stars: metal fractions reported as optimal in the compilation~\cite{Singh2026}, which used another criterion (see Section~\ref{sec:data}). (b)~Resistance $J$ of six three-dimensional designs at $r=50$ on $64^3$ cells, and the infimum $J^*(r,\phi)$ (black). (c)~Computed melting times divided by the lower bound (LB, solid) and the upper bound (UB, dashed) of~\eqref{eq:comp_enclosure}, for fins with the optimal profile and for uniform plates. The heat capacity of the metal is $C_f=0$ or $C_f=C_p$, where $C_p$ is that of the melting material.}
  \label{fig:composite}
\end{figure}

\emph{Two dimensions, fine fins.} We solve $-\divg(K\nabla u_1)=\rho L\one_{\Omp}$ in 121 cases on half of a periodic cell, with $100\times160$ grid points and the spacing $\ell_\perp/H=0.02$ in the standard case. All designs in a comparison contain exactly the same amount of metal. We compare the discretized optimal profile with uniform fins, with a linear taper $a=2\phi(1-\zeta)$, with a quadratic taper $a=3\phi(1-\zeta)^2$ (both limited to $a\le1$, with the amount of metal kept), with a layer of melting material in front of the metal, and with the limit profile $a_\infty(\zeta)=\frac12\big[1-\big(\frac{1-2\phi}{1-2\phi\zeta}\big)^2\big]$ for $r\to\infty$ and $\phi<\frac12$. In Phase~I the layer is optimal and gives $J/J^*\le1.00005$. The discretized optimal profile gives $1.00133$ to $1.00799$ in Phase~II and $1.00078$ to $1.01046$ in Phase~III. It beats uniform fins, the linear taper and the quadratic taper at all 14 pairs $(r,\phi)$ with the fine spacing, and the layer at all ten pairs with $r>2$. It beats $a_\infty$ at ten of eleven pairs. The exception is $(200,0.20)$, where the exact values differ only by $2.01\times10^{-4}$ and the grid error is larger ($1.007992$ against $1.007929$).

When grid and spacing are refined together at $(r,\phi)=(50,0.65)$, with $\ell_\perp/H=0.2$, $0.1$, $0.05$, $0.025$, the ratio falls like $J/J^*=1.2413$, $1.0635$, $1.0162$, $1.0041$. The quotient $(J/J^*-1)/(\ell_\perp/H)^2$ goes from $6.031$ to $6.558$, consistent with the rate $O(\ell_\perp^2/H^2)$ in~\eqref{eq:recovery_quad}. For the coarse spacings $\ell_\perp/H=0.40$ and $0.20$ on the fixed grid, uniform fins are slightly better than the discretized optimal profile at this pair.

\begin{table}[t]
\centering
\caption{Selected two-dimensional computations for Theorem~\ref{thm:composite}: the ratio $J/J^*(r,\phi)$ for the spacing $\ell_\perp/H=0.02$ on $100\times160$ grid points. All designs in a row contain the same amount of metal. ``Layer'' is the design with the melting material at the heated face and the metal behind it.}
\label{tab:thm2}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{lrrrrrr}
\toprule
Regime & $r$ & $\phi$ & Optimal profile & Uniform fins & Linear taper & Layer \\
\midrule
Phase~I & $1.5$ & $0.20$ & $\mathbf{1.00003}$ & $1.13639$ & $1.23523$ & $1.00003$ \\
Phase~I & $1.5$ & $0.40$ & $\mathbf{1.00005}$ & $1.38895$ & $1.79926$ & $1.00005$ \\
Phase~I ($r=r_c$) & $2.0$ & $0.25$ & $\mathbf{1.00003}$ & $1.06671$ & $1.15938$ & $1.00003$ \\
Phase~II & $5.0$ & $0.15$ & $\mathbf{1.00133}$ & $1.06506$ & $1.00668$ & $1.44845$ \\
Phase~II & $10.0$ & $0.30$ & $\mathbf{1.00148}$ & $1.04412$ & $1.04884$ & $2.70385$ \\
Phase~II & $50.0$ & $0.05$ & $\mathbf{1.00697}$ & $1.25968$ & $1.02054$ & $4.12790$ \\
Phase~II & $50.0$ & $0.15$ & $\mathbf{1.00509}$ & $1.18978$ & $1.01266$ & $8.43969$ \\
Phase~II & $50.0$ & $0.20$ & $\mathbf{1.00455}$ & $1.15148$ & $1.02346$ & $9.94148$ \\
Phase~II & $200.0$ & $0.20$ & $\mathbf{1.00799}$ & $1.16409$ & $1.03422$ & $37.87777$ \\
Phase~III & $10.0$ & $0.65$ & $\mathbf{1.00078}$ & $1.15893$ & $1.63726$ & $2.77822$ \\
Phase~III & $50.0$ & $0.65$ & $\mathbf{1.00297}$ & $1.11070$ & $1.55408$ & $12.75714$ \\
Phase~III & $200.0$ & $0.65$ & $\mathbf{1.01046}$ & $1.10652$ & $1.54776$ & $50.25927$ \\
\bottomrule
\end{tabular}
\end{table}

\emph{Three dimensions.} In 148 computations on $64^3$ and $96^3$ cells with periodic side walls we compare six designs: fins with the optimal profile, uniform plates, plates with a linear taper, the gyroid and Schwarz-P lattices, and branched trees. Every one of them satisfies $J\ge J^*(r,\phi)$, and the smallest ratio is $J/J^*=1.0175$, at $r=10$ and $\phi=0.50$. On these grids the plates are only a few cells thick and partly incomplete, and their spacing is coarse. The lateral resistance of a plate grows like $r\ell_\perp^2/H^2$, so at high contrast other designs are often better than the discretized optimal profile. At $r=50$ on $64^3$ cells, uniform plates win at $\phi=0.20$ ($1.2311$ against $1.2866$) and the linear taper wins at $\phi=0.05$ ($1.3986$ against $1.4207$). At $r=200$ and $r=1000$, some other design wins in nine of twelve cases, and two more are ties; at $r=1000$ and $\phi=0.10$ the Schwarz-P lattice reaches $4.61$ against $11.05$. This does not contradict the theorem, which needs fine spacing; with $\ell_\perp/H=0.02$ in two dimensions the optimal profile wins clearly ($1.00455$ against $1.15148$ for uniform fins at $r=50$, $\phi=0.20$). At $r=50$ on $64^3$ cells the lattices have $J/J^*$ between $1.5361$ and $3.7691$, and the trees between $2.7444$ and $3.5080$.

\emph{Melting times.} In 32 runs on $32^3$ cells with periodic side walls we follow the melting until it is complete, for four designs (fins with the optimal profile, uniform plates, gyroid, trees), for $C_f=0$ and $C_f=C_p$, and for $\Ste$ from $0.2$ to $5.0$. Both inequalities~\eqref{eq:comp_enclosure} hold in every run: $\tmelt$ is between $1.51$ and $7.92$ times its lower bound, and $\tbar$ is between $0.1249$ and $0.4524$ times its upper bound.

\subsection{Charge and discharge (Theorem~\ref{thm:cyclic})}

We solve the periodic heat-conduction problem with melting in one dimension (28 runs), and on $16^3$ cells for a slab with fins and periodic side walls (4 runs). Every run is followed until it is periodic up to $3.4\times10^{-11}$. The melting temperature is $300\,\mathrm{K}$, and the wall temperature varies on the scale of $10\,\mathrm{K}$. The Clausius balance~\eqref{eq:clausius} holds up to $0.53\%$ in one dimension and up to $3.93\%$ in three. Figure~\ref{fig:cyclic} and Table~\ref{tab:cyclic} show the results. We write $d=\tau_+/\tau_c$ for the fraction of the cycle that is used for charging, $\Phi_{\mathrm{univ}}(d)$ for the floor in the first inequality of~\eqref{eq:cyc_phi}, and $\Phi_{\mathrm{sharp}}=\frac43\Phi_{\mathrm{univ}}$ for the value that results if charge and discharge both follow the optimum of the reduced problem.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig3_cyclic_battery_ramp.pdf}
  \caption{\textbf{Dissipation of one-dimensional thermal batteries (Theorem~\ref{thm:cyclic}).} (a)~Dissipation divided by the floor $\frac{4}{\tau_c}\|\Delta h_+\|_{H^{-1}_K}^2$ at $d=0.50$, for the same swing of the stored heat, equal to the latent heat. The green bar is a material without phase change ($\Theta$ linear). The other four bars are at $\Ste=0.01$. ``Optimal $t^{2/3}$ ramp'' means the wall temperature for which the front of the reduced problem moves like $t^{2/3}$. (b)~The same quotient when charge and discharge take different times, at $\Ste=0.02$. All values lie above the floor $\frac14(\frac1d+\frac1{1-d})$, which is smallest at $d=\frac12$.}
  \label{fig:cyclic}
\end{figure}

\begin{table}[t]
\centering
\caption{Selected simulated cycles and the floors of Theorem~\ref{thm:cyclic}. ``Swing'' is the swing of the stored heat in units of the latent heat, $\Delta\chi$ the swing of the mean liquid fraction, $\Sigma_{\mathrm{lb}}$ the lower bound for the entropy production in~\eqref{eq:cyc_sigma}, with the maximum of $T$ over the whole cycle. The last two columns are the relative error in~\eqref{eq:clausius} and the largest difference between the states at the beginning and at the end of a cycle. The last four rows are for slabs with fins, with $r=50$ and $\phi=0.25$; $\Phi_{\mathrm{sharp}}$ is not defined there. Three of them have plates that do not vary in one horizontal direction, and one has the optimal profile of Theorem~\ref{thm:composite}, discretized with conductivity that varies in all three directions.}
\label{tab:cyclic}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{lcrrrrrrrr}
\toprule
Protocol & $d$ & $\Ste$ & Swing & $\Delta\chi$ & $\Phi/\Phi_{\mathrm{univ}}$ & $\Phi/\Phi_{\mathrm{sharp}}$ & $\Sigma/\Sigma_{\mathrm{lb}}$ & Clausius & Periodicity \\
\midrule
No phase change, constant flux & $0.50$ & --- & $1.0000$ & $0.0000$ & $1.0267$ & $0.7700$ & $1.0655$ & $3.60\times 10^{-3}$ & $1.02\times 10^{-11}$ \\
$t^{2/3}$ ramp & $0.50$ & $0.010$ & $1.0000$ & $0.9871$ & $1.3316$ & $0.9987$ & $1.4522$ & $7.34\times 10^{-4}$ & $1.0\times 10^{-13}$ \\
Constant $T_w$ & $0.50$ & $0.010$ & $1.0000$ & $0.9902$ & $1.4975$ & $1.1231$ & $1.5993$ & $3.31\times 10^{-3}$ & $1.3\times 10^{-13}$ \\
Constant flux & $0.50$ & $0.010$ & $1.0000$ & $0.9808$ & $1.5042$ & $1.1281$ & $1.7098$ & $3.57\times 10^{-4}$ & $3.9\times 10^{-13}$ \\
Sinusoidal $T_w$ & $0.50$ & $0.010$ & $1.0000$ & $0.9999$ & $1.5734$ & $1.1801$ & $1.7458$ & $4.12\times 10^{-4}$ & $1.2\times 10^{-13}$ \\
$t^{2/3}$ ramp & $0.50$ & $0.005$ & $1.0044$ & $0.9978$ & $1.3322$ & $0.9991$ & $1.4549$ & $5.57\times 10^{-4}$ & $1.0\times 10^{-13}$ \\
$t^{2/3}$ ramp & $0.15$ & $0.020$ & $1.0756$ & $1.0000$ & $1.3192$ & $0.9894$ & $1.6132$ & $2.15\times 10^{-3}$ & $6.4\times 10^{-15}$ \\
Constant $T_w$ & $0.15$ & $0.020$ & $1.0624$ & $1.0000$ & $1.5017$ & $1.1263$ & $1.7139$ & $5.30\times 10^{-3}$ & $5.1\times 10^{-15}$ \\
\midrule
Constant $T_w$, uniform plates & $0.50$ & $0.100$ & $0.8060$ & --- & $4.4733$ & --- & $4.5576$ & $2.51\times 10^{-2}$ & $3.4\times 10^{-11}$ \\
$t^{2/3}$ ramp, uniform plates & $0.50$ & $0.100$ & $0.8244$ & --- & $3.0325$ & --- & $3.1086$ & $2.63\times 10^{-2}$ & $1.1\times 10^{-15}$ \\
$t^{2/3}$ ramp, optimal profile & $0.50$ & $0.100$ & $0.8245$ & --- & $2.8662$ & --- & $2.9380$ & $2.86\times 10^{-2}$ & $2.9\times 10^{-15}$ \\
$t^{2/3}$ ramp, uniform plates & $0.25$ & $0.100$ & $0.8491$ & --- & $2.9590$ & --- & $3.0783$ & $3.93\times 10^{-2}$ & $3.7\times 10^{-16}$ \\
\bottomrule
\end{tabular}
\end{table}

At $d=0.50$ and equal swing, the dissipation divided by the floor is $1.0267$ for a material without phase change, $1.3316$ for the $t^{2/3}$ ramp, $1.4975$ for constant wall temperature, $1.5042$ for constant flux and $1.5734$ for a sinusoidal wall temperature. The first value agrees with the asymptotic law $1+\frac4{15}\frac{\tau_{\mathrm{diff}}}{\tau_c}$ at $\tau_{\mathrm{diff}}/\tau_c=0.1$; the exact ratio there is $1.02707$. The factor $4/3$ is the optimum of the reduced problem for $\Ste\to0$ and not a lower bound at a positive Stefan number: at $\Ste=0.01$ the $t^{2/3}$ ramp lies slightly below it, at $0.9987\times\frac43$, because the material also stores sensible heat. The quotient tends to $4/3$ from below when $\Ste$ decreases ($0.9991\times\frac43$ at $\Ste=0.005$). The ramp saves $11.07\%$ compared with constant wall temperature, close to the limit $1/9$ of Xia, Chen, and Sun~\cite{Xia2010}. For six values of $d$ from $0.15$ to $0.80$ the results follow the shape of the floor. At $d=0.15$ the floor is $1.961$, the ramp gives $2.587$ and the constant wall temperature $2.945$, in units of $\frac4{\tau_c}\|\Delta h_+\|_{H^{-1}_K}^2$.

For the slab with uniform plates, the ramp lowers the dissipation by $29.3\%$ compared with constant wall temperature, at a slightly larger swing; divided by the floor, it falls by $32.2\%$. Together with fins of the optimal profile the quotient falls further, from $3.0325$ to $2.8662$.

\subsection{Crystal growth (Theorem~\ref{thm:dendrite})}

We simulate compact crystals on $96^3$ to $160^3$ cells with the phase-field model of Karma and Rappel~\cite{Karma1998}, in 15 runs with isotropic ($\varepsilon_4=0$) and cubic ($\varepsilon_4=0.05$) surface energy. In this model, $W_0$ is the width of the diffuse interface, $d_0=0.8839\,W_0$ the capillary length, $\Delta=c_p\Delta T_{\mathrm{sub}}/L$ the undercooling, $\tau_0$ the time scale of attachment ($0.4$ unless another value is given) and $\beta_0$ the kinetic coefficient that follows from it. The surface energy is $\gamma(\bn)=\sigma a_s(\bn)$ with $a_s(\bn)=1-3\varepsilon_4+4\varepsilon_4\sum_in_i^4$. We use this $\sigma$ in $R^*$ also for cubic crystals; the ceiling $2/R^*$ for the gain in surface energy, divided by $\sigma\Delta V_s$, then follows from~\eqref{eq:gt_tight}. The melt starts at the temperature of the cold boundary, so $\mathcal{E}_0=0$ and $2/R^*=\Delta/d_0$. Figure~\ref{fig:dendrite}a and Table~\ref{tab:dendrite} show the results.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig4_dendrite_3d_ceiling.pdf}
  \caption{\textbf{Crystal growth and the ceiling of Theorem~\ref{thm:dendrite}.} (a)~Twelve phase-field runs on $96^3$ cells: gain in area per new solid volume for isotropic crystals (blue circles), gain in surface energy per new solid volume for cubic crystals (purple diamonds), the same for three slower attachment time scales $\tau_0$ (red triangles), and the sum of all terms in the energy balance~\eqref{eq:gt_balance} for the isotropic runs (green squares). Black line: the ceiling $2/R^*=\Delta/d_0$. (b)~Directional solidification of five Pb--Sn alloys, compiled in~\cite{Sari2024PbSn}: area density $S_v\approx2/\lambda_2$ from the measured spacing $\lambda_2$ of secondary arms (blue circles), the same with the smallest spacing (green diamonds), and the curvature $2/R_{\mathrm{tip}}$ of computed dendrite tips (orange triangles), compared with $2/R^*$ for an estimated Gibbs--Thomson coefficient (black line).}
  \label{fig:dendrite}
\end{figure}

\begin{table}[t]
\centering
\caption{Selected phase-field runs and the ceiling $2/R^*$ of Theorem~\ref{thm:dendrite}, in units of $W_0^{-1}$. $A_f/A_{\mathrm{sph}}$ compares the final area with that of a sphere of the same volume. $\Delta\mathcal{F}_\gamma$ is the gain in surface energy divided by $\sigma$, and ``Ratio'' is $\Delta\mathcal{F}_\gamma/\Delta V_s$ divided by $2/R^*$. ``Diffusion'' is the dissipation by heat conduction per new solid volume, ``$H^{-1}$'' its lower bound as computed for the diffuse model, and ``Error'' the relative error of the energy balance. The last three rows refine the grid at fixed $W_0$ in a box of the size $76.8\,W_0$.}
\label{tab:dendrite}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{lcrrrrrrrrr}
\toprule
Case & Grid & $\Delta$ & $\beta_0$ & $A_f/A_{\mathrm{sph}}$ & $\Delta\mathcal{F}_\gamma/\Delta V_s$ & $2/R^*$ & Ratio & Diffusion & $H^{-1}$ & Error \\
\midrule
Isotropic & $96^3$ & $0.35$ & $0.077$ & $0.9909$ & $0.1718$ & $0.3960$ & $0.4338$ & $0.1012$ & $0.0825$ & $-2.20\%$ \\
Isotropic & $96^3$ & $0.65$ & $0.077$ & $0.9919$ & $0.1877$ & $0.7354$ & $0.2553$ & $0.1919$ & $0.1050$ & $-3.78\%$ \\
Isotropic & $96^3$ & $0.75$ & $0.077$ & $0.9921$ & $0.1881$ & $0.8485$ & $0.2217$ & $0.2023$ & $0.0977$ & $-4.13\%$ \\
Cubic & $96^3$ & $0.45$ & $0.077$ & $1.0000$ & $0.1756$ & $0.5091$ & $0.3450$ & $0.1444$ & $0.1027$ & $-2.64\%$ \\
Cubic & $96^3$ & $0.65$ & $0.077$ & $1.0018$ & $0.1758$ & $0.7354$ & $0.2391$ & $0.2000$ & $0.1063$ & $-3.59\%$ \\
Cubic & $96^3$ & $0.75$ & $0.077$ & $1.0017$ & $0.1756$ & $0.8485$ & $0.2070$ & $0.2107$ & $0.0981$ & $-3.94\%$ \\
Cubic, $\tau_0=1.0$ & $96^3$ & $0.65$ & $0.607$ & $0.9951$ & $0.2080$ & $0.7354$ & $0.2829$ & $0.1545$ & $0.0955$ & $-2.47\%$ \\
Cubic, $\tau_0=2.5$ & $96^3$ & $0.65$ & $1.933$ & $0.9886$ & $0.2442$ & $0.7354$ & $0.3321$ & $0.1040$ & $0.0739$ & $-1.37\%$ \\
Cubic, $\tau_0=5.0$ & $96^3$ & $0.65$ & $4.142$ & $0.9823$ & $0.2750$ & $0.7354$ & $0.3739$ & $0.0678$ & $0.0526$ & $-0.61\%$ \\
Cubic, fixed $W_0$ & $96^3$ & $0.65$ & $0.077$ & $0.9994$ & $0.1915$ & $0.7354$ & $0.2604$ & $0.1834$ & $0.1041$ & $-3.73\%$ \\
Cubic, fixed $W_0$ & $128^3$ & $0.65$ & $0.077$ & $1.0008$ & $0.1908$ & $0.7354$ & $0.2594$ & $0.1833$ & $0.1041$ & $-3.85\%$ \\
Cubic, fixed $W_0$ & $160^3$ & $0.65$ & $0.077$ & $1.0016$ & $0.1905$ & $0.7354$ & $0.2590$ & $0.1832$ & $0.1041$ & $-3.89\%$ \\
\bottomrule
\end{tabular}
\end{table}

All runs lie below the ceiling, at $0.4338$ times the ceiling or less. The crystals stay nearly spherical, with $A_f/A_{\mathrm{sph}}$ between $0.982$ and $1.002$. So these runs test compact growth and not branched dendrites. Values below one are possible because area and volume are measured with a diffuse interface. The model differs from the hypotheses of Theorem~\ref{thm:dendrite} in three points. The interface has a finite width. For cubic crystals the kinetic coefficient depends on the direction, between $\frac{11}{12}\beta_0$ and $1.05\,\beta_0$, while (H5.2) assumes a constant $\beta_k$. And the kinetic term in the discrete balance is the relaxation of the phase field, not $\int V_n^2\,\dd A$ on a sharp interface. The energy balance~\eqref{eq:gt_balance} closes with an error between $-4.14\%$ and $-0.60\%$. At fixed $W_0$ this error does not decrease with the grid ($-3.73\%$, $-3.85\%$, $-3.89\%$), so it comes largely from the finite width of the interface.

\subsection{Published data}\label{sec:data}

Finally we place Theorems~\ref{thm:rb_stefan}--\ref{thm:darcy} and~\ref{thm:dendrite} beside data from four open-access articles: 39 experimental runs~\cite{Khan2025,Diani2021} and 15 entries from compilations~\cite{Singh2026,Sari2024PbSn} (Table~\ref{tab:exp}). The real systems lose heat, are driven by a constant flux, start below the melting point or contain a solute. They lie outside our hypotheses, so the data give orders of magnitude and do not test the theorems. None of these articles tests Theorem~\ref{thm:cyclic}.
\begin{itemize}
  \item \emph{Paraffin and aluminum foam, heated from below~\cite{Khan2025}.} Khan and Diani melted two paraffins in a cube with the side $40\,\mathrm{mm}$, empty and filled with aluminum foams of 10, 20 and 40 pores per inch (PPI). Of 24 runs we use 22; two runs stopped early at the safety limit of the heater. With standard data for paraffin, and with the correlation of Bhattacharya, Calmidi, and Mahajan~\cite{Bhattacharya2002} for the conductivity of the foam, $\Nub$ is at most $0.0024$ times the ceiling of Theorem~\ref{thm:rb_stefan} for pure paraffin, and at most $0.2207$ times the ceiling of Theorem~\ref{thm:darcy} for the foams. For the paraffin RT64HC at $20\,\mathrm{W}$ the melting time grows with the number of pores per inch ($2042$, $2429$ and $2684\,\mathrm{s}$), and the empty cube ($2412\,\mathrm{s}$) lies between the first two foams.
  \item \emph{Copper foam, heated from the side~\cite{Diani2021}.} Diani and Rossetto melted three paraffins in copper foams. Of 18 rows we use 17; one row carries the label of another one. The measured melting times are $35.9$ to $63.9$ times the lower bound that Theorem~\ref{thm:composite} gives for an isothermal wall and pure conduction.
  \item \emph{Optimal metal fractions~\cite{Singh2026}.} Singh, Rangarajan, and Sammakia compiled ten optimal metal fractions between $0.08$ and $0.50$ for aluminum foams and fins. They refer to other criteria than $\Dres$ at fixed $\phi$. Nine of them lie in Phase~II, and one, with $r\approx700$ and $\phi=0.50$, lies in Phase~III, just above $\phi_c(700)\approx0.4993$ (Figure~\ref{fig:composite}a).
  \item \emph{Dendrites in Pb--Sn alloys~\cite{Sari2024PbSn}.} Sari et al.\ compiled the spacing of secondary arms for five alloys, together with undercoolings and tip radii from a model. With the Gibbs--Thomson coefficient $6.5\times10^{-8}\,\mathrm{K\cdot m}$ from~\cite{Kurz1998}, the area density $S_v\approx2/\lambda_2$ is between $1.08\times10^{-3}$ and $3.80\times10^{-3}$ times $2/R^*$, and the tip curvature $2/R_{\mathrm{tip}}$ between $1.35\times10^{-2}$ and $1.61\times10^{-2}$ times $2/R^*$ (Figure~\ref{fig:dendrite}b). In these alloys most of the undercooling comes from the solute, so this is a comparison of scales only.
\end{itemize}

\begin{table}[t]
\centering
\caption{Published data beside the bounds. ``Rows'' gives the number of rows in the source and the number that we use.}
\label{tab:exp}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{llccl}
\toprule
Data & Source & Rows & Theorem & Observed ratio \\
\midrule
Paraffin, heated from below & Khan and Diani~\cite{Khan2025} & $6 \to 4$ & \ref{thm:rb_stefan} & $\Nub/\text{ceiling} \le 0.0024$ \\
Al foam, heated from below & Khan and Diani~\cite{Khan2025} & $18 \to 18$ & \ref{thm:darcy} & $\Nub/\text{ceiling} \le 0.2207$ \\
Cu foam, heated from the side & Diani and Rossetto~\cite{Diani2021} & $18 \to 17$ & \ref{thm:composite} & $\tmelt/\text{lower bound} \in [35.9, 63.9]$ \\
Optimal metal fractions & Singh et al.~\cite{Singh2026} & $10 \to 10$ & \ref{thm:composite} & $9$ in Phase~II, $1$ in Phase~III \\
Pb--Sn dendrites & Sari et al.~\cite{Sari2024PbSn} & $5 \to 5$ & \ref{thm:dendrite} & $S_v/(2/R^*) \le 0.0038$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Scope Boundaries, and Open Questions}
\label{sec:discussion}

The five conditional variational results established in Theorems~\ref{thm:rb_stefan}--\ref{thm:dendrite} share a unifying principle: even when an evolving phase boundary exhibits vigorous convective scalloping, arbitrary 3D composite fin topology, porous drag, cyclic phase reversal, or dendritic branching, testing the canonical enthalpy conservation law against static wall-anchored elliptic and boundary-layer weights yields non-perturbative, closure-free global constraints without ever solving for the free boundary (with exact closed-form attainment or optimality established for $J^*(r,\phi)$ in Theorem~\ref{thm:composite} and the separate reduced 1D sharp-front problem in Theorem~\ref{thm:cyclic}).

\subsection{Explicit Scope Boundaries}
Each theorem holds under the following physical hypotheses and not beyond them:
\begin{itemize}
  \item \textbf{Theorem~\ref{thm:rb_stefan} (RB--Stefan):} Conditional on Leray--Hopf weak solutions obeying the stated enthalpy-dissipation and kinetic-energy inequalities; requires initially at-or-above-melting data ($\theta \ge 0$), an isothermal driven wall, equal solid--liquid density ($\rho_s = \rho_\ell$, no volume-change shrinkage flow), and no fluid seepage inside any mushy zone ($\bu = \mathbf{0}$ a.e.\ on $\{\chi < 1\}$). Admissible non-planar initial melt seeds/velocities $(\eta_0,\mathcal{K}_0)$ are permitted to break planar-conduction symmetry (and are not required for validity of the inequality itself). The bottom-heated ceiling~\eqref{eq:rb_nu} is an ultimate $\Ra^{1/2}$ upper bound (as in fixed-wall Doering--Constantin theory~\cite{Doering1996}); the top-heating converse~\eqref{eq:rb_top_nu} depends on $\mathcal{K}_0/\Ra$ when $K_0 > 0$ and becomes strictly $\Ra$-independent specifically for quiescent initial data ($\bu_0 = \mathbf{0}$) satisfying the independent moment condition $\mu_0^{\mathrm{(top)}} < 1$.
  \item \textbf{Theorem~\ref{thm:composite} (Composite PCM--Fin):} Applies to pure conduction ($\bu \equiv \mathbf{0}$) from zero initial enthalpy ($h(\cdot,0) = 0$) with fixed wall superheat $\Delta T > 0$, symmetric uniformly elliptic conductivity, and a driven boundary patch on every connected component. Equation~\eqref{eq:comp_enclosure} provides two distinct one-sided bounds---on complete melting time $\tmelt$ and (whenever $\tmelt \in (0,T]$) on mean melting time $\tbar$---across arbitrary 3D Lipschitz domains and $L^\infty$ composites, whereas the exact three-phase architectural infimum $J^*(r,\phi)$ of dimensionless resistance holds on one-face-heated isotropic two-phase prismatic slabs for positive metal fractions $\phi \in (0,1)$ (with the pure-PCM endpoint $\phi=0$ giving $J^*(r,0)=1/3$, and a fixed-$r>2$ $C^2$ transition at $\phi_c(r)$); $J^*(r,\phi)$ is attained at finite scale in Phase~I ($1 < r \le 2$), whereas in Phases~II--III ($r > 2$) it is a strict homogenized infimum approached at $O(\ell_\perp^2/H^2)$ on tiled rectangular cells and $o(1)$ (without that stated rate) on general Lipschitz cross-sections.
  \item \textbf{Theorem~\ref{thm:darcy} (Darcy--Brinkman--Forchheimer):} Conditional on weak solutions obeying the stated energy and dissipation inequalities under bottom heating (with a separate top-heating converse requiring quiescent initial data $\bu_0 = \mathbf{0}$ and $\mu_0^{(\mathrm{top})} < 1$), $0 \le \theta \le \Delta T$, an isothermal driven wall, admissible initial enthalpy fraction $\eta_0 < 1$ and finite initial kinetic energy $\mathcal{K}_{0,\varepsilon}$, no mushy-zone seepage ($\bu = \mathbf{0}$ a.e.\ on $\{\chi < 1\}$), local thermal equilibrium ($\theta_f = \theta_s = \theta$), $\Da \in (0,\infty)$, a rigid homogeneous isotropic porous matrix, and no-slip velocity for $\Lambda > 0$ (or impermeable velocity $\bu\cdot\bn|_{\partial\Om}=0$ for $\Lambda = 0$); the pure-Darcy ceiling~\eqref{eq:dbf_darcy_lin} is affine linear in $\RaD$ (retaining a nonzero conduction intercept), and the $\Raeff^{1/2}/\Lambda^{1/2}$ Brinkman ceiling~\eqref{eq:dbf_brink_closed} requires $\Lambda > 0$. Local thermal non-equilibrium between metal struts and paraffin introduces an additional internal heat-exchange resistance.
  \item \textbf{Theorem~\ref{thm:cyclic} (Cyclic Thermal Battery):} The kinematic $H^{-1}_K$ dissipation floor~\eqref{eq:cyc_phi} and the volume-integral entropy lower bound~\eqref{eq:cyc_sigma} require positive absolute temperatures (for~\eqref{eq:cyc_sigma}), symmetric uniformly elliptic $L^\infty$ conductivity tensors $K(x)$, actual $\tau_c$-periodicity, and the pure-conduction PDE $\partial_t h = \divg(K\nabla T)$ (not bare \textup{(H4.3)(b)}); conductive constitutive non-attainment additionally requires a nonzero enthalpy swing ($\Delta h_+ \ne 0$ in $V'$) and a fixed time-independent single-valued constitutive temperature law $T = \Theta(x,h)$. Identifying $\Sigma_{\mathrm{cyc}}$ with the boundary Clausius integral $-\int_0^{\tau_c}\frac{\dot{Q}_{\mathrm{in}}}{T_w}\,\dd t$ (as an equality in the regular case~\textup{(H4.3)(a)} or as a one-sided lower bound in the weak dissipative case~\textup{(H4.3)(b)}) and deducing the round-trip exergy-efficiency ceiling~\eqref{eq:cyc_eta} additionally require the periodic Clausius hypothesis \textup{(H4.3)} and $\Xi_{\mathrm{in}} > 0$ for $\eta_{\mathrm{ex}}$, whereas the Clausius--Gouy--Stodola balance~\eqref{eq:clausius} also holds under 3D Boussinesq convection of a homogeneous fluid with negligible viscous heating. The $4/3$ sharp-front separation factor~\eqref{eq:sharp_43} is proved in a separate reduced 1D quasi-steady $\Ste \to 0^+$ full-traversal quadratic-dissipation problem (embedding the $s^* \propto t^{2/3}$, $T_w^* - T_m \propto t^{1/3}$ optimum of Xia, Chen, and Sun~\cite{Xia2010}---and the small-$\Delta T/T_m$ limit of~\cite{Gordon1990}---against the universal $H^{-1}_k$ floor).
  \item \textbf{Theorem~\ref{thm:dendrite} (Wulff Gibbs--Thomson):} Conditional on a prescribed classical $C^{2,1}$ pre-pinch-off evolution on $(0,T]$ with $L^2$/surface-energy limits as $t \to 0^+$ (and contact curves staying on smooth $C^2$ wall patches away from edges/corners); requires equal volumetric heat capacity ($\rho_s c_{p,s} = \rho_\ell c_{p,\ell}$) and strictly coercive surface-energy density ($\gamma > 0$ on $\mathbb{S}^2$), does not prove existence from incompatible initial data, and omits the kinetic term identically when $\beta_k = 0$. The simplified ceiling $\Delta A/\Delta V_s \le 2/R^*$ requires an interior isotropic crystal with $T_0 \equiv T_w$, $\Delta T_{\mathrm{sub}} > 0$, and $\Delta V_s > 0$. Part~3 provides endpoint interfacial-energy suppression ($\Fsurf(t) \le \Fsurf(0)$) and monotone decrease of the driven free energy $\mathcal{L}(t)$, distinct from dynamical linear morphological stability. Comparisons against alloy solidification data~\cite{Sari2024PbSn} where solutal undercooling dominates thermal undercooling serve as order-of-magnitude scale checks rather than exact equality tests.
\end{itemize}

\subsection{Open Questions}
\begin{openquestion}[Density-mismatch convective melting]
\label{oq:density}
Extend Theorem~\ref{thm:rb_stefan} to unequal solid and liquid densities ($\rho_s \ne \rho_\ell$, e.g.\ water--ice where $\rho_s/\rho_\ell \approx 0.917$), where volume change across the moving front generates a nonzero interfacial normal velocity $\bu\cdot\bn_\Gamma = (1 - \rho_s/\rho_\ell)V_n$ and breaks the zero-net-slice-flux cancellation~\eqref{eq:rb_slice}.
\end{openquestion}

\begin{openquestion}[Finite-Prandtl convective melting exponent]
\label{oq:prandtl}
Determine whether infinite- or finite-Prandtl Boussinesq--Stefan melting admits a tighter asymptotic scaling than $\Nub \lesssim \Ra^{1/2}$ (e.g., $\Ra^{1/3}\ln^p\Ra$ at $\mathrm{Pr}=\infty$ or with interface-curvature regularization), or whether interface scalloping sustains higher transport than planar walls.
\end{openquestion}

\begin{openquestion}[Coupled convective--conductive 3D fin topology optimization]
\label{oq:coupled_fin}
Determine the exact global infimum of melting time when buoyancy-driven natural convection inside $\Omp$ competes directly with conductive fin placement $\Omf$, bridging Theorems~\ref{thm:rb_stefan}--\ref{thm:darcy} in heterogeneous 3D architectures.
\end{openquestion}

\begin{openquestion}[Weak dissipative extension of Theorem~\ref{thm:dendrite} past pinch-off]
\label{oq:weak_gt}
Prove whether a dissipative weak-solution framework (such as varifold or phase-field $\Gamma$-limits of~\eqref{eq:gt_bulk}--\eqref{eq:gt_bc}) preserves the driven Wulff specific-area and $H^{-1}_{K_{\max}}$ dissipation inequality~\eqref{eq:gt_tight} across topological pinch-off and coarsening singularities.
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}